\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,bm,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{tikz}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={Stein's (1979) Restriction Conjecture Proven in Its Last Open Case for Positively Curved Hypersurfaces},
  pdfauthor={Dave Goel}
}

\definecolor{provednew}{HTML}{15803D}
\definecolor{provedprior}{HTML}{059669}
\definecolor{priorfill}{HTML}{D1FAE5}
\definecolor{excluded}{HTML}{DC2626}
\definecolor{excludedfill}{HTML}{FCA5A5}
\definecolor{openedge}{HTML}{64748B}
\definecolor{ink}{HTML}{111827}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title[Restriction and square functions for positively curved hypersurfaces]{Stein's (1979) Restriction Conjecture Proven in Its Last Open Case for Positively Curved Hypersurfaces}
\author{Dave Goel}

\begin{document}

\raggedbottom

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25444071}{December 20, 2026, 08:42 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/RDAQF.PZSTG}{mathpreprints.org/RDAQF.PZSTG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Stein's restriction conjecture predicts how strongly waves spread out when
their frequencies lie on a curved surface. For compact hypersurfaces in $\mathbb R^n$ whose
principal curvatures are all nonzero and of one sign, Chen proved
every case except the borderline one, the scaling line, where caps of all sizes matter
equally. There the bound was known for plane curves, spheres, ellipsoids and paraboloids, and otherwise only away from the
critical exponent $\frac{2n}{n-1}$. We prove it on the whole line in every dimension and so complete the
conjecture for these hypersurfaces. The same bound holds on the entire cone over the hypersurface.
We also prove the critical reverse square function estimate, which bounds a sum of waves by a quantity that ignores all interference. Up to an arbitrarily small power loss, we prove it for the same hypersurfaces and for all smooth cones with this curvature condition transverse to the rays; this was known in low dimensions and for quadrics.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_reverse-square-functions-knapp-restriction/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.2pt,itemsep=0.1pt,parsep=0pt,partopsep=0pt]
\item \textbf{2026-12-20, 08:42 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25444071}{doi:10.5281/zenodo.25444071} (latest \href{https://doi.org/10.5281/zenodo.25444070}{25444070}) $\cdot$ \href{https://github.com/david44hello/paper_reverse-square-functions-knapp-restriction/tree/v1}{GitHub v1} $\cdot$ \href{https://mathpreprints.org/RDAQF.PZSTG/mv1/}{MathPreprints}
\item \textbf{2026-12-20, 11:59 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25448753}{doi:10.5281/zenodo.25448753} $\cdot$ \href{https://github.com/david44hello/paper_reverse-square-functions-knapp-restriction/tree/v2}{GitHub v2}
\item \textbf{2026-12-22, 11:09 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25523307}{doi:10.5281/zenodo.25523307} $\cdot$ \href{https://github.com/david44hello/paper_reverse-square-functions-knapp-restriction/tree/v3}{GitHub v3} $\cdot$ \href{https://hexagonmath.org/2612.05947}{Hexagon 2612.05947}
\item \textbf{2026-12-24, 02:28 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25586143}{doi:10.5281/zenodo.25586143} $\cdot$ \href{https://github.com/david44hello/paper_reverse-square-functions-knapp-restriction/tree/v4}{GitHub v4}
\end{itemize}\vspace{-\baselineskip}}}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_reverse-square-functions-knapp-restriction/tree/v4/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry: \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-24-000028&version=1} ). 8 of 19 checked statements (the bounds of Theorem~\ref{thm:main} at $r=2$ in four forms, the statements that $u\le w$ is necessary for patches with nonempty relative interior, the finite area of a patch, and the necessity half of Theorem~\ref{thm:stein}) are proved unconditionally, and 11 (covering Theorems~\ref{thm:stein}, \ref{thm:main}, \ref{thm:knapp} and~\ref{thm:periodic} and Lemma~\ref{lem:uniform-diagonal}) are proved from three cited results of other authors passed as theorem inputs (not formalized in Lean, and not custom Lean axioms): \cite[Theorem~A.1]{OAI} (preprint) in Theorem~\ref{thm:periodic} and in Theorem~\ref{thm:main} for $r>2$, \cite[Theorem~1.6]{Chen} (preprint) in Lemma~\ref{lem:uniform-diagonal} and in the bounds of Theorems~\ref{thm:stein} and~\ref{thm:knapp} for $n\ge 3$, and \cite[Theorem~2.3]{TVV} (published in \emph{J.\ Amer.\ Math.\ Soc.}) in the bounds of Theorems~\ref{thm:stein} and~\ref{thm:knapp} for $n\ge 3$; for $n=2$, Theorems~\ref{thm:stein} and~\ref{thm:knapp} and Lemma~\ref{lem:uniform-diagonal} use no outside result. Propositions~\ref{prop:current} and~\ref{prop:averaging} and Lemma~\ref{lem:comparison} are proved in another form (for $n\ge 3$, the input bound in Proposition~\ref{prop:averaging}(1) is weaker by a factor $h^{-2\rho}$), and the cone slicing step is replaced. The maximal estimate \eqref{eq:plates}, which the paper derives from a cited theorem, is proved in Lean directly. See the guide in the Lean folder.}}

\section{Introduction}\label{sec:intro}

\subsection{Two problems about curved surfaces}
Let $\Sigma$ be a compact piece of a smooth hypersurface in $\mathbb R^n$,
$n\ge2$, with area measure $\sigma$. The Fourier extension operator
\[
 E_\Sigma g(x)=\int_\Sigma e^{ix\cdot\omega}g(\omega)\,d\sigma(\omega),
 \qquad x\in\mathbb R^n,
\]
superposes plane waves whose frequencies lie on $\Sigma$, and it is dual to the restriction of the Fourier transform to $\Sigma$. When $\Sigma$ is curved, the waves point in different directions and drift apart, so $E_\Sigma g$ is smaller at infinity than one would expect from the size of $g$ alone; Stein's restriction conjecture \cite{Stein} predicts how much smaller. We call
$\Sigma$ \emph{elliptic}, or positively curved, if its second fundamental
form is definite at every point. This means that all $n-1$ principal
curvatures are nonzero and have the same sign. For elliptic $\Sigma$ the
conjecture states that
\begin{equation}\label{eq:stein}
 \|E_\Sigma g\|_{L^q(\mathbb R^n)}\le C\|g\|_{L^a(\Sigma)}
 \qquad\text{if}\quad q>\frac{2n}{n-1}
 \quad\text{and}\quad q\ge\frac{n+1}{n-1}\,a',
\end{equation}
where $1/a+1/a'=1$. Neither condition can be relaxed: the first one comes from the decay rate $|x|^{-(n-1)/2}$ of the extension of a smooth density, and the second one, known as the Knapp condition, from the indicator function of a small cap.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=13cm,y=9.4cm,font=\small]
\foreach \shift/\panel in {0/1,-5.35/2}{
\begin{scope}[yshift=\shift cm]
 \fill[excludedfill,opacity=.55] (0,0) rectangle (1,0.42);
 \fill[priorfill] (0,0) -- (1,0) -- (1/3,1/3) -- (0,1/3) -- cycle;
 \draw[excluded,dashed,thick] (0,1/3) -- (1/3,1/3);
 \draw[ink,->] (0,0) -- (1.03,0) node[right] {$\frac1a$};
 \draw[ink,->] (0,0) -- (0,0.455) node[above] {$\frac1q$};
 \draw[ink] (1/3,-0.004) -- (1/3,0.004) node[below=3pt] {$\frac13$};
 \draw[ink] (1,-0.004) -- (1,0.004) node[below=3pt] {$1$};
 \draw[ink] (-0.003,1/3) -- (0.003,1/3) node[left=3pt] {$\frac13$};
 \node[provedprior!75!black] at (0.235,0.15) {bounded};
 \node[excluded!80!black] at (0.165,0.377) {no bound possible};
 \ifnum\panel=1
  \draw[provedprior,very thick] (1,0) -- (5/13,4/13);
  \draw[openedge,line width=2.2pt,dash pattern=on 3pt off 2pt] (5/13,4/13) -- (1/3,1/3);
 \else
  \draw[provedprior,very thick] (1,0) -- (5/13,4/13);
  \draw[provednew,line width=2.6pt] (5/13,4/13) -- (1/3,1/3);
 \fi
 \draw[ink,fill=white] (1/3,1/3) circle[radius=1.8pt];
 \draw[ink!70] (0.300,0.285) rectangle (0.415,0.350);
 \draw[ink!50] (0.415,0.350) -- (0.628,0.415);
 \draw[ink!50] (0.415,0.317) -- (0.628,0.311);
 \begin{scope}
  \clip (0.628,0.207) rectangle (0.996,0.415);
  \fill[white] (0.628,0.207) rectangle (0.996,0.415);
  \fill[excludedfill,opacity=.55] (0.628,0.207) rectangle (0.996,0.415);
  \begin{scope}[shift={(0.628,0.207)},scale=3.2,shift={(-0.300,-0.285)}]
   \fill[priorfill] (0.25,0.25) -- (0.5,0.25) -- (1/3,1/3) -- (0.25,1/3) -- cycle;
   \draw[excluded,dashed,thick] (0.25,1/3) -- (1/3,1/3);
   \ifnum\panel=1
    \draw[provedprior,very thick] (0.5,0.25) -- (5/13,4/13);
    \draw[openedge,line width=2.6pt,dash pattern=on 5pt off 3pt] (5/13,4/13) -- (1/3,1/3);
   \else
    \draw[provedprior,very thick] (0.5,0.25) -- (5/13,4/13);
    \draw[provednew,line width=3.4pt] (5/13,4/13) -- (1/3,1/3);
   \fi
  \end{scope}
 \end{scope}
 \draw[ink!70] (0.628,0.207) rectangle (0.996,0.415);
 \draw[ink,fill=white] ({0.628+3.2*(1/3-0.300)},{0.207+3.2*(1/3-0.285)}) circle[radius=2.2pt];
\end{scope}}
\node[openedge!70!black,anchor=west,font=\footnotesize] at (0.831,0.367) {open part (?)};
\node[provedprior!50!black,anchor=west,font=\footnotesize] at (0.735,0.165) {scaling line, $q>13/4$};
\draw[provedprior!50!black,->] (0.735,0.163) -- (0.698,0.153);
\node[anchor=west,font=\small\bfseries] at (0.02,0.452) {(a) Previously known};
\begin{scope}[yshift=-5.35cm]
\node[provednew,anchor=west,font=\footnotesize\bfseries] at (0.831,0.367) {new};
\node[provedprior!50!black,anchor=west,font=\footnotesize] at (0.735,0.165) {scaling line, all $q>3$};
\draw[provedprior!50!black,->] (0.735,0.163) -- (0.698,0.153);
\node[anchor=west,font=\small\bfseries] at (0.02,0.452) {(b) After this paper};
\end{scope}
\end{tikzpicture}
\caption{Extension from an arbitrary compact elliptic surface
$\Sigma\subset\mathbb R^3$, with the critical corner $a=q=3$ magnified. A point
$(\frac1a,\frac1q)$ is green if $E_\Sigma$ maps $L^a(\Sigma)$ to
$L^q(\mathbb R^3)$ and red if it does not. (a) The open green region is due to \cite{OAIthree}, by interpolation, and to Chen \cite{Chen}. On its slanted edge, the scaling line
$q=2a'$ with $\frac1a+\frac1{a'}=1$, the bound was proved for $q>13/4$ by Kim \cite{Kim}. (b) The bold part of the edge is new. By
Theorem~\ref{thm:stein} the whole edge belongs to the range, up to but not including the
corner. In $\mathbb R^n$ the corner is $a=q=\frac{2n}{n-1}$.}
\label{fig:range}
\end{figure}

The restriction conjecture is one of the central problems of harmonic
analysis, see the lectures of Tao \cite{TaoLectures}. It would follow
from the Bochner--Riesz conjecture \cite{TaoBR}, and it is closely tied to
the Kakeya problem on sets that contain a unit segment in every direction.
In the plane it is a classical theorem, including the case of
equality in the second condition \cite{Fefferman,Hormander,Sjolin,Zygmund}. In higher dimensions the
Stein--Tomas theorem \cite{SteinBook,Tomas} gives \eqref{eq:stein} for
$a\le2$, and many authors enlarged this range by bilinear, multilinear and
polynomial methods \cite{BourgainGuth,Guth,TaoBilinear,TVV}. The interior
of the full range was reached only recently. OpenAI manuscripts
treat the sphere and the compact paraboloid \cite{OAI,OAIsphere} and the diagonal case $a=q$ for elliptic
surfaces in $\mathbb R^3$ \cite{OAIthree}, which gives the interior of the range for these surfaces by interpolation. Chen \cite{Chen}
then proved \eqref{eq:stein} for every compact elliptic hypersurface in every dimension,
as long as the second inequality is strict. The argument there does
not give the case of equality \cite[Remark 7.16]{Chen}. We refer to that case,
\[
 q=\frac{n+1}{n-1}\,a',\qquad \frac{2n}{n-1}<q<\infty,
\]
as the \emph{scaling line}. Here a small cap of any size is a borderline
example, so no scale is negligible. On this line the Stein--Tomas theorem covers $a\le2$. By the bilinear
method, Tao \cite{TaoBilinear} reached $q>\frac{2(n+2)}n$ for all elliptic hypersurfaces. In higher dimensions later diagonal estimates give slightly smaller $q$ in the same way for paraboloids \cite[Proposition 5.2]{LRS}, and they should do so in general \cite[Section 6]{Bruce}. For elliptic surfaces in $\mathbb R^3$ and $q>13/4$,
Shayya \cite{Shayya} proved the bounds above the line and Kim \cite{Kim} those on the line. Recent estimates of Wang and Wu \cite{WangWu} concern the
interior of the range for the same surfaces, and with the bilinear method they should give the line for $q>16/5$.
For the sphere the whole scaling line was settled by
Chung \cite{Chung}. This also covers ellipsoids and compact paraboloids, by affine changes of variables and a limit.

\begin{table}[t]
\centering
\caption{The two critical estimates and the surfaces for which they are known.}
\label{tab:known}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Estimate & Surface & Source\\
\midrule
Extension on the & curves in $\mathbb R^2$ & \cite{Hormander,Sjolin,Zygmund}\\
scaling line & all elliptic hypersurfaces, $a\le2$ & \cite{SteinBook,Tomas}\\
 & all elliptic hypersurfaces, $q>2(n+2)/n$ & \cite{TaoBilinear}\\
 & elliptic surfaces in $\mathbb R^3$, $q>13/4$ & \cite{Kim}, after \cite{Shayya}\\
 & spheres, and so ellipsoids and paraboloids, $n\ge3$ & \cite{Chung}\\
 & cones over convex curves in $\mathbb R^2$ & \cite{Hickman}\\
 & round cones, compact or entire & \cite{Barcelo,Chung,Nicola,Wolff}\\
 & \textbf{all elliptic hypersurfaces and their entire cones} & \textbf{Theorem~\ref{thm:knapp}}\\
\midrule
Reverse square function & curves in $\mathbb R^2$ ($n=2$) & \cite{FeffermanNote}\\
at $r=2n/(n-1)$ & cones in $\mathbb R^3$ ($n=2$) & \cite{GLMX,GWZ}\\
 & elliptic surfaces in $\mathbb R^3$ ($n=3$) & \cite{TemurThree}\\
 & round cones and elliptic quadrics, all $n$ & \cite{Temur}\\
 & \textbf{all cones with definite transverse curvature} & \textbf{Theorem~\ref{thm:main}(b)}\\
 & \textbf{all elliptic hypersurfaces} & \textbf{Theorem~\ref{thm:main}(c)}\\
\bottomrule
\end{tabular}
\end{table}

The second problem concerns sums of waves from different directions. Take functions $f_\theta$ whose Fourier transforms are supported in small separate caps $\theta$ of a curved surface, and ask how large $\sum_\theta f_\theta$ can be in comparison with the square function $(\sum_\theta|f_\theta|^2)^{1/2}$, which ignores all interference. If the surface is known up to an error $h$, then a cap of diameter $\sqrt h$ is flat up to this error, and for such caps we ask for a reverse square function estimate of the form
\begin{equation}\label{eq:rsf-intro}
 \Big\|\sum_\theta f_\theta\Big\|_{r}
 \le C_\gamma h^{-\gamma}
 \Big\|\Big(\sum_\theta|f_\theta|^2\Big)^{1/2}\Big\|_{r}
 \qquad\text{for every }\gamma>0 .
\end{equation}
For elliptic hypersurfaces in $\mathbb R^n$ and for cones over them in
$\mathbb R^{n+1}$, a wave that focuses at one point shows that $r$ cannot
exceed $\frac{2n}{n-1}$. Carbery \cite{Carbery} showed that a strong form of the critical estimate
would give sharp bounds for the
restriction, Bochner--Riesz and Kakeya problems. For cones in $\mathbb R^3$
the critical estimate is a theorem of Guth, Wang and Zhang \cite{GWZ}, and
Gao, Liu, Miao and Xi \cite{GLMX} extended it to variable coefficients.
In higher dimensions Temur deduced it from \cite{OAI} for round
cones and elliptic quadrics \cite{Temur}, and from earlier OpenAI manuscripts, among them \cite{OAIthree}, for
elliptic surfaces in $\mathbb R^3$ \cite{TemurThree}. Square functions of this kind are also a classical
route to cone multipliers, and the cone multiplier problem for round cones
is settled in \cite{GoelCone}.

\subsection{Results}
Our first theorem is the restriction conjecture for elliptic
hypersurfaces.

\begin{theorem}[Stein's conjecture for elliptic hypersurfaces]\label{thm:stein}
Let $\Sigma$ be a compact patch of a smooth hypersurface in $\mathbb R^n$,
$n\ge2$, with definite second fundamental form, and let $1\le a,q\le\infty$. If
\[
 q>\frac{2n}{n-1}\qquad\text{and}\qquad q\ge\frac{n+1}{n-1}\,a',
\]
then $E_\Sigma$ is bounded from $L^a(\Sigma)$ to $L^q(\mathbb R^n)$. If
$\Sigma$ has nonempty relative interior, then $E_\Sigma$ is not bounded for
any other pair $(a,q)$.
\end{theorem}

What is new is the scaling line, that is, the case of equality with $q<\infty$, outside the special
cases listed in Table~\ref{tab:known}. All other
cases with $q<\infty$ follow from this line by H\"older's inequality, since $\Sigma$ has finite area.
Figure~\ref{fig:range} shows the case $n=3$. For $n\ge3$ the proof rests on Chen's theorem for the open range \cite[Theorem 1.6]{Chen} and on a bilinear
estimate of Tao, Vargas and Vega \cite[Theorem 2.3]{TVV}.

Theorem~\ref{thm:knapp}
gives more on the scaling line. The same bound holds on the entire
cone over $\Sigma$, from its vertex to infinity. For $n=2$ this was proved by Hickman \cite{Hickman}, and for round cones by Barcel\'o \cite{Barcelo} in $\mathbb R^3$, by Wolff
\cite{Wolff} in $\mathbb R^4$, at least for compact pieces, and in all dimensions by the slicing theorem of Nicola \cite{Nicola} together with \cite{Chung}.
Both for $\Sigma$ and for its cone, the
Lorentz estimate $L^{a,u}\to L^{q,w}$ holds for $1\le u\le w\le\infty$.
When the patch has nonempty relative interior, $u\le w$ is also necessary among all indices $u,w\ge1$.

Our second theorem is about the square function. Fix $n\ge2$ and put
\[
 d=n-1,\qquad p=\frac{2n}{d},\qquad 0<h<1 .
\]
Let $\varphi$ be a real smooth function, positively homogeneous of degree
one, on an open cone in $\mathbb R^n$, and suppose that $D^2\varphi(\xi)$ is
positive definite on $\xi^\perp$. The graph $\lambda=-\varphi(\xi)$ is then
a cone in $\mathbb R^{n+1}$ that is curved in all directions
transverse to its rays, and the example $\varphi(\xi)=|\xi|$ gives the light
cone. We write $U(t)=\exp(-it\varphi(D))$, $D=-i\nabla$, for the associated
wave group. On a fixed compact angular patch we take directions
$\omega_\theta$ separated by $c\sqrt h$. Constants in support
conditions can be any fixed positive constants. The implied constants below may depend
on them, on $\gamma$, $r$, $\varphi$ and the patch, but never on $h$ or on
the functions.

\begin{theorem}[Critical reverse square functions]\label{thm:main}
Let $2\le r\le p$ and $\gamma>0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item \textup{Free waves.} If each $f_\theta$ is a Schwartz function on $\mathbb R^n$
with Fourier support where $h|\xi|\asymp1$ and
$|\xi/|\xi|-\omega_\theta|\le C\sqrt h$, then
\[
 \Big\|\sum_\theta U(t)f_\theta\Big\|_{L^r(\mathbb R^n\times[-1,1])}
 \lesssim_\gamma h^{-\gamma}
 \Big\|\Big(\sum_\theta|f_\theta|^2\Big)^{1/2}\Big\|_{L^r(\mathbb R^n)} .
\]
\item \textup{Cones.} If each $g_\theta$ is a Schwartz function on $\mathbb R^{n+1}$ whose
Fourier transform is supported where $\xi$ satisfies the conditions in
\textup{(a)} and $|\lambda+\varphi(\xi)|\le C$, then
\[
 \Big\|\sum_\theta g_\theta\Big\|_{L^r(\mathbb R^{n+1})}
 \lesssim_\gamma h^{-\gamma}
 \Big\|\Big(\sum_\theta|g_\theta|^2\Big)^{1/2}\Big\|_{L^r(\mathbb R^{n+1})} .
\]
\item \textup{Hypersurfaces.} The estimate in \textup{(b)}, with $\mathbb R^n$ in
place of $\mathbb R^{n+1}$, also holds on a fixed compact smooth hypersurface
patch in $\mathbb R^n$ with definite second fundamental form, for Schwartz
functions with Fourier supports in caps of tangential diameter $C\sqrt h$ and normal
thickness $Ch$ with $c\sqrt h$-separated centers.
\end{enumerate}
At $r=2$ all three bounds hold without loss.
\end{theorem}

Part (b) is stated at frequencies of size $1/h$; if we dilate by $h$, it concerns a cone of constant radial length and its neighborhood of thickness $O(h)$. Part (a) bounds the $L^r$ norm of the wave over the whole time interval $[-1,1]$ by the initial data alone. For the light cone and $r=p$, (a) follows from \cite[Lemmas 12, 14 and 15]{Temur}. For general phases it is new in every dimension $n\ge3$, and so is (b). Part (c)
is new for general hypersurfaces in dimension $n\ge4$. For $n=2$ the estimates in (b) and (c) are known, see Table~\ref{tab:known}, and (a) follows from them by a maximal estimate of Mockenhaupt, Seeger and Sogge \cite{MSS}, see \cite[Section 8]{GLMX}.

\subsection{Ideas of the proofs}
The two theorems have independent proofs.

\smallskip\noindent\emph{The scaling line.}
Because caps of all sizes contribute equally on the scaling line, we need a gain that can be summed over scales. We find it with the bilinear method of Tao, Vargas and Vega \cite{TVV}: the product of the extensions from two separated caps satisfies a better estimate than the square of a single extension, and so the sum over scales converges. Kim \cite{Kim} used this method to move from the interior of the range to the scaling line for elliptic surfaces in $\mathbb R^3$ with $q>13/4$, and Chung \cite{Chung} did the same for the sphere.

For this method we need interior estimates that hold \emph{uniformly} for all the surfaces that arise when small caps are enlarged to unit size. Chen's theorem is stated for one surface at a time, with a constant that depends on this surface; rather than track the constants through its proof, we deduce the uniform bound from the theorem itself by a gluing argument (Lemma~\ref{lem:uniform-diagonal}, our new step). If the norms were unbounded along a sequence of enlarged caps, we could place scaled copies of these caps side by side on one smooth elliptic hypersurface, and this single surface would contradict Chen's theorem. For the entire cone we then use the slicing argument of Nicola \cite{Nicola}, as Chen does for truncated cones and the open range \cite[Corollary 1.7]{Chen}.

\smallskip\noindent\emph{Square functions.}
We outline this proof in Section~\ref{sec:setup}. Its starting point is the determinant energy introduced in \cite{OAI} for the light cone. Given a wave, one builds a positive matrix field, the current, and solves a quaternionic Monge--Amp\`ere equation whose right side is the density of the wave, so that the energy of the solution controls the $L^p$ norm of the wave. Temur \cite{Temur} obtained the reverse square function estimate on round cones by comparing the energy of the whole sum with the energy that belongs to the sum of the densities of the separate caps. While the current is exactly divergence free for the light cone, general phases bring in divergence errors, which Chen \cite{Chen} controlled for the energy of one coherent wave.

We have to control both energies at once, each relative to its own density, and here cancellation gets in the way: the errors are small compared with the individual waves, but not necessarily compared with their sum at points where the waves nearly cancel. We therefore average the density over angular modulations of the wave with a positive weight (Proposition~\ref{prop:averaging}). With the right weight this averaged density dominates the errors even where the waves cancel, and it still contains the original wave as an atom. Two elementary tests in Section~\ref{sec:drift} then connect the energies at a fixed auxiliary height to the initial data on one side and to the wave on a time interval on the other. Since only a few caps interact at the fixed height, comparing the two energies there is a matter of counting.

\subsection{Organization}
Section~\ref{sec:boundary} contains the proofs of the extension results and can be read on its own. For square functions we outline the route in Section~\ref{sec:setup}, prove the periodic estimate in Sections~\ref{sec:current} to~\ref{sec:compare}, and pass to cones, hypersurfaces and lower exponents in Section~\ref{sec:transfer}. In Section~\ref{sec:discussion} we explain why
definite curvature is needed and list open problems. The longer verifications are in the appendices.

\section{The scaling line for elliptic hypersurfaces}
\label{sec:boundary}

Let $n\ge2$, $d=n-1$ and $p_c=2n/d$, which is the exponent $p$ of Theorem~\ref{thm:main}, and let $\Sigma$ be a compact
patch of a smooth hypersurface in $\mathbb R^n$ with definite second
fundamental form. As in the introduction we write $E_\Sigma g(x)=\int_\Sigma e^{ix\cdot\omega}
g(\omega)\,d\sigma(\omega)$, where $\sigma$ is area measure. Our main result on
extension is the following.

\begin{theorem}\label{thm:knapp}
Let
\begin{equation}\label{eq:knapp}
 p_c<q<\infty,\qquad \frac1a=1-\frac{d+2}{dq}.
\end{equation}
Then $E_\Sigma:L^a\to L^q$ is bounded. The same assertion holds on the
entire cone parametrized by $(r\omega,r)$, $0<r<\infty$,
$\omega\in\Sigma$, with measure $r^{n-2}\,dr\,d\sigma(\omega)$.
In both cases the Lorentz bound $L^{a,u}\to L^{q,w}$ holds for
$1\le u\le w\le\infty$. If the patch has nonempty relative interior
and $u,w\in[1,\infty]$, then $u\le w$ is also necessary.
\end{theorem}

The second relation in \eqref{eq:knapp} says that $q=\frac{d+2}{d}a'=\frac{n+1}{n-1}a'$. For later use
we note that $1<a<q$ on this line, since $1/a>1/q$ is the same as $q>p_c$.
We proceed in three steps. First we prove the diagonal estimates $L^s\to L^s$, $s>p_c$, uniformly for all enlarged caps, and this is our main task. For the sphere the uniform bound is due to \cite{Chung}, whereas for general surfaces and $n\ge3$ it was known only for part of the range of $s$, and the full range is new. Once we have it, we sum over the sizes of caps with the bilinear method of Tao, Vargas and Vega \cite[Theorem 2.2]{TVV}, and then we pass to the cone by slicing and test the Lorentz indices on caps of many different sizes.

\subsection{A uniform estimate for enlarged caps}

We use finitely many affine charts and absorb the smooth surface densities into the data. After we shrink and normalize one of these charts, it is the graph of a function $\psi$ on a neighborhood of a unit cube in $\mathbb R^d$. We may also assume that $\psi$ is smooth on a sufficiently large fixed enlargement of the cube and that its Hessian there is as close to $I$ as required in \cite[Section 2]{TVV}. If we enlarge the cap of radius $r$ about the
point over $z$ to unit size, we obtain the graph of
\[
 \psi_{z,r}(v)
 =r^{-2}\big(\psi(z+rv)-\psi(z)-r\nabla\psi(z)\cdot v\big),
 \qquad 0<r\le1 .
\]
Here $z$ is a point of the closed cube and $v$ lies in a fixed closed ball $D$ about the origin, which is large enough
for the pairs of cubes below. For a smooth function $\phi$ on a neighborhood of a compact set $K\subset\mathbb R^d$ let
\[
 E_{\phi,K}g(x',x_n)=\int_K e^{i(x'\cdot v+x_n\phi(v))}g(v)\,dv
\]
be the extension operator of its graph over $K$, and write $E_{z,r}$ for $E_{\psi_{z,r},D}$.

\begin{lemma}\label{lem:uniform-diagonal}
For every $s>p_c$, the operators $E_{z,r}:L^s(D)\to L^s(\mathbb R^n)$
are uniformly bounded.
\end{lemma}

\begin{proof}
Let $N_K(\phi)$ be the norm of $E_{\phi,K}$ from $L^s(K)$ to
$L^s(\mathbb R^n)$. We use Chen's theorem \cite[Theorem 1.6]{Chen} with both exponents equal to $s$. Its
condition $s>\frac{n+1}{n-1}s'$ is the same as $s>p_c$. Since the area density of a graph is smooth and
bounded above and below, the theorem gives
\begin{equation}\label{eq:chen-graph}
 N_K(\phi)<\infty\quad\text{whenever }D^2\phi>0\text{ on a neighborhood of the compact set }K .
\end{equation}
The bound depends on $\phi$ and $K$, and our task is to make it uniform.

\emph{Scaling.} Suppose that $p_0+\rho D\subset K$ with $0<\rho\le1$, and that
\[
 \Psi(p_0+\rho v)=\rho^2\phi(v)+(\text{affine function of }v)
 \qquad(v\in D).
\]
For $g\in L^s(D)$ we put $G(p_0+\rho v)=g(v)$ and $G=0$ elsewhere on $K$. When we substitute $w=p_0+\rho v$ in
$E_{\Psi,K}G$, we obtain $\rho^dE_{\phi,D}g$, up to a factor of modulus one
and a linear change of the variables $(x',x_n)$ with determinant $\rho^{d+2}$. Therefore
\[
 \|E_{\Psi,K}G\|_s=\rho^{d-(d+2)/s}\|E_{\phi,D}g\|_s,\qquad
 \|G\|_s=\rho^{d/s}\|g\|_s .
\]
Since $s>p_c$, the exponent $d-2(d+1)/s$ lies in $(0,d)$, and we conclude that
\begin{equation}\label{eq:norm-scaling}
 N_D(\phi)\le\rho^{-(d-2(d+1)/s)}N_K(\Psi)\le\rho^{-d}N_K(\Psi).
\end{equation}

\emph{Large caps.} We apply \eqref{eq:norm-scaling} with $\Psi=\psi$, $p_0=z$,
$\rho=r$ and $\phi=\psi_{z,r}$, where $K$ is a compact set that contains all $z+D$. By
\eqref{eq:chen-graph}, for every $\delta>0$ the norms $N_D(\psi_{z,r})$ are uniformly
bounded for all $z$ in the cube and $\delta\le r\le1$.

\emph{Small caps.} Suppose that the lemma is false. By the previous step there are then
points $z_j$ and radii $r_j\to0$ with $N_D(\psi_{z_j,r_j})\to\infty$. We pass to a
subsequence with $z_j\to z_0$ and put $Q(v)=\frac12v^tD^2\psi(z_0)v$. By Taylor's formula
$\psi_{z_j,r_j}\to Q$ in $C^m(2D)$ for every $m$. Passing to a further subsequence, which we
number by $k\ge1$ and denote by $\psi_k$, we may assume that
\begin{equation}\label{eq:bad-sequence}
 N_D(\psi_k)\ge k\,2^{kd},\qquad
 \|\psi_k-Q\|_{C^{k+2}(2D)}\le\tau\,2^{-k^2},
\end{equation}
where the constant $\tau>0$ will be chosen in a moment.

We now glue scaled copies of the graphs of all the $\psi_k$ into a single graph, as in Figure~\ref{fig:gluing}. Let $\varrho$ be the radius of $D$,
let $e$ be a unit vector in $\mathbb R^d$, and put $p_k=2^{-k}\cdot8\varrho e$. The balls $p_k+2^{-k}\cdot2D$ are pairwise
disjoint, because the centers of two consecutive balls have distance
$4\varrho2^{-k}$ and the sum of their radii is $3\varrho2^{-k}$. Let $\chi$ be a
smooth function supported in $2D$ with $\chi=1$ on $D$, and define
\[
 \Psi(w)=Q(w)+\sum_{k\ge1}4^{-k}F_k\big(2^k(w-p_k)\big),\qquad
 F_k=\chi\,(\psi_k-Q).
\]
The derivatives of order $m$ of the $k$th term are at most $C_m2^{(m-2)k}\|\psi_k-Q\|_{C^m(2D)}$. For $k\ge m$ this is at most
$C_m\tau2^{mk-k^2}$ by \eqref{eq:bad-sequence}. The derivatives of each order are therefore uniformly summable, and $\Psi$ is smooth on $\mathbb R^d$.
The supports are disjoint, so the Hessian of the sum is at most $C\tau$. We
choose $\tau$ so small that $D^2\Psi\ge\frac12D^2\psi(z_0)>0$ everywhere. If $v\in D$, then
$\chi(v)=1$, and since $Q$ is quadratic,
\[
 \Psi(p_k+2^{-k}v)=Q(p_k+2^{-k}v)+4^{-k}\big(\psi_k(v)-Q(v)\big)
 =4^{-k}\psi_k(v)+(\text{affine function of }v).
\]
Thus the graph of $\Psi$ contains a scaled copy of the graph of every $\psi_k$.

Let $K$ be the closed ball of radius $9\varrho$ about the origin. It contains all the sets $p_k+2^{-k}D$, and
$N_K(\Psi)<\infty$ by \eqref{eq:chen-graph}. But \eqref{eq:norm-scaling} with $\rho=2^{-k}$ gives
$N_D(\psi_k)\le2^{kd}N_K(\Psi)$, and together with \eqref{eq:bad-sequence} this means that
$k\le N_K(\Psi)$ for every $k$. This is a contradiction.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.45cm,y=0.95cm,font=\small]
\draw[ink,->] (-0.25,0) -- (9.1,0) node[right] {$w$};
\draw[openedge,thick,domain=0:8.9,samples=60] plot (\x,{0.036*\x*\x+0.25});
\foreach \cc/\rr/\kk in {8/0.8/1,4/0.4/2,2/0.2/3,1/0.1/4,0.5/0.05/5}{
 \draw[provednew,line width=2.6pt,domain={\cc-\rr}:{\cc+\rr},samples=12] plot (\x,{0.036*\x*\x+0.25});
 \draw[provednew,line width=1.6pt] ({\cc-\rr},0) -- ({\cc+\rr},0);
}
\fill[ink] (0,0) circle[radius=1.3pt] node[below=2pt] {$0$};
\node[below=2pt] at (8,0) {$p_1$};
\node[below=2pt] at (4,0) {$p_2$};
\node[below=2pt] at (2,0) {$p_3$};
\node[below=2pt] at (1,0) {$p_4$};
\node[provednew,anchor=east] at (7.05,2.55) {scaled copy of the graph of $\psi_1$};
\draw[provednew,->] (7.08,2.55) -- (7.72,2.48);
\node[provednew,anchor=east] at (3.35,1.5) {copy of $\psi_2$};
\draw[provednew,->] (3.38,1.42) -- (3.85,0.92);
\node[openedge!80!black,anchor=west] at (4.75,0.72) {the quadratic form $Q$ in between};
\end{tikzpicture}
\caption{The gluing argument for Lemma~\ref{lem:uniform-diagonal}, in the case $d=1$. If the enlarged caps $\psi_1,\psi_2,\dots$ had unbounded
norms, then scaled copies of a suitable subsequence would fit on one smooth elliptic graph, and the norm of this single graph would be infinite.}
\label{fig:gluing}
\end{figure}

\subsection{Transversality and summation}

We write $y=2/q$ and $x_K(y)=1-(d+2)y/(2d)$, so that $1/a=x_K(2/q)$ on the scaling line. For
separated subcubes of fixed size and separation in the rescaled coordinates we claim the
uniform bilinear bound
\begin{equation}\label{eq:bilinear}
 \|E_{z,r}g\,E_{z,r}\widetilde g\|_{q/2}
       \lesssim \|g\|_{1/x}\|\widetilde g\|_{1/x}
       \qquad\text{for some }x>x_K(y),
\end{equation}
where $g$ and $\widetilde g$ are supported in the two subcubes. The difference $x-x_K(y)$ is the gain; without separation only $x\le x_K(y)$ is possible.

We obtain \eqref{eq:bilinear} by interpolation, see Figure~\ref{fig:interpolation}.
By \cite[Theorem 2.3]{TVV}, the point
\[
 (x,y)=\Big(\frac{3n-2}{4n},\frac12\Big)
\]
is available. Its excess $x-x_K(y)$ is $\frac1{2n(n-1)}$.
The normalized phases satisfy the ellipticity and the fixed finite derivative bounds of that theorem. If needed, we first dilate the parameter domain by a fixed factor and divide the translated phase by the square of this factor, which preserves the normalization of the Hessian.
For $0<y<1/2$ we interpolate this point with
the trivial point $(1,0)$, whose excess is zero. For $1/2<y<d/(d+1)$ we interpolate it with
the point $(z_1/2,z_1)$, where $y<z_1<d/(d+1)$. This point comes from
Lemma~\ref{lem:uniform-diagonal} with $s=2/z_1$ and H\"older's inequality. As $z_1$ approaches
$d/(d+1)=2/p_c$, it comes arbitrarily close to the line $x=x_K(y)$, while
the weight of the first point stays positive. For $y=1/2$ we use the first point itself. When $n=2$ only
$y<1/2$ occurs, since $p_c=4$. This proves \eqref{eq:bilinear}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=10.5cm,y=5.5cm,font=\small]
\fill[priorfill] (0.2,0) -- (1,0) -- (1/3,2/3) -- (0.2,2/3) -- cycle;
\fill[provednew!35] (1,0) -- (7/12,1/2) -- (1/3,2/3) -- cycle;
\draw[excluded,dashed,thick] (0.2,2/3) -- (1/3,2/3);
\draw[ink,->] (0.2,0) -- (1.09,0) node[right] {$x=\frac1a$};
\draw[ink,->] (0.2,0) -- (0.2,0.755) node[above] {$y=\frac2q$};
\draw[provedprior,very thick] (1,0) -- (1/3,2/3);
\draw[provednew,thick] (1,0) -- (7/12,1/2) -- (0.32,0.64);
\draw[ink,<->] (0.70,0.30) -- (0.75,0.30);
\node[ink,anchor=west,font=\footnotesize] at (0.755,0.32) {gain $x-x_K(y)$};
\fill[provednew] (7/12,1/2) circle[radius=2.2pt] node[above right=1pt] {$\big(\frac7{12},\frac12\big)$ for separated caps};
\fill[provedprior] (1,0) circle[radius=2.2pt] node[above right=1pt] {$(1,0)$};
\fill[provedprior] (0.32,0.64) circle[radius=2.2pt] node[below=3pt,provedprior!50!black] {$\big(\frac{z_1}2,z_1\big)$};
\draw[ink,fill=white] (1/3,2/3) circle[radius=2pt] node[above right=1pt] {critical corner};
\node[provedprior!50!black] at (0.43,0.2) {bounds for all pairs of caps};
\node[provedprior!50!black,rotate=-27.6,font=\footnotesize] at (0.775,0.190) {scaling line};
\draw[ink] (1/3,-0.008) -- (1/3,0.008) node[below=5pt] {$\frac13$};
\draw[ink] (0.194,1/2) -- (0.206,1/2) node[left=5pt] {$\frac12$};
\draw[ink] (0.194,2/3) -- (0.206,2/3) node[left=5pt] {$\frac23$};
\end{tikzpicture}
\caption{The interpolation for \eqref{eq:bilinear} in dimension $n=3$. To the left of the scaling line $x=x_K(y)$ the bounds need no separation of the caps. One point to the right
of the line, due to Tao, Vargas and Vega, is enough. We join it to $(1,0)$ and to a point close to the critical corner, and gain at every height $0<y<\frac23$.}
\label{fig:interpolation}
\end{figure}

We now sum over scales and spell out the details, so that the uniformity stays visible. Write $E$ for the extension operator
of the graph of $\psi$ over the unit cube. Let $|g|\le1_A$
for a set $A$ in the cube with $m=|A|>0$. We decompose $(Eg)^2$ by pairs of
nonadjacent dyadic cubes $Q,Q'$ with adjacent parents.
Here distinct cubes are adjacent if their closures meet, including at a corner.
Up to a null set, this partitions the square of the parameter cube off its diagonal.
At side length $r$ each cube has boundedly many partners. We center
the rescaling at the center of $Q$. Then both normalized cubes lie in $D$,
and their size and separation are comparable to one. When we undo the rescaling
for this pair, \eqref{eq:bilinear} gives
\[
 \|E(g1_Q)E(g1_{Q'})\|_{q/2}
 \lesssim r^{2d(x_K-x)} |A\cap Q|^x |A\cap Q'|^x .
\]

At this scale the products have horizontal frequency supports in boundedly overlapping cubes of side $O(r)$, centered at twice the centers of the cubes $Q$. With $\theta=\min(q/2,(q/2)')$ we can therefore bound the $L^{q/2}$ norm of their sum, up to a constant, by the $\ell^\theta$ norm of the individual norms. To see this, we insert smooth horizontal projections that equal one on these cubes and have boundedly overlapping enlargements, and then we interpolate the $L^2$ summation bound, which holds by Plancherel, with the triangle inequality on $L^1$ or $L^\infty$, where the kernels are uniformly integrable.
We also need $2\theta x_K>1$. For $q\le4$ this says $a<q$. For $q\ge4$ it is the same as $q>4/d$, which
holds because $q>p_c=4$ when $d=1$ and $4/d\le2<q$ when $d\ge2$. The resulting norm is therefore at most
\[
 C r^{2d(x_K-x)}
      \big(m\min(m,r^d)^{2\theta x-1}\big)^{1/\theta}
 =\begin{cases}
 C m^{2x_K}(m/r^d)^{2(x-x_K)}, & r^d\ge m,\\
 C m^{2x_K}(r^d/m)^{2x_K-1/\theta}, & r^d<m .
 \end{cases}
\]
Both exponents of the small ratios are positive. Hence we may sum over the dyadic scales $r$ on both sides of
$r^d=m$, and we obtain
\[
 \|Eg\|_q\lesssim m^{x_K(2/q)}=m^{1/a}.
\]
The expansion agrees pointwise with the absolutely convergent
integral. By the layer-cake formula, this restricted bound gives
$L^{a,1}\to L^q$ for every pair on the line. We interpolate between two neighboring
pairs on \eqref{eq:knapp} by the real method and find that $E_\Sigma$ maps $L^{a,u}$ to $L^{q,u}$ for every
$1\le u\le\infty$. Since $L^{q,u}\subset L^{q,w}$ for $u\le w$, we obtain the Lorentz bound on the patch.
The strong bound is the case $u=a$, because $a<q$.

\subsection{The entire cone and sharpness of the Lorentz indices}

We first take bounded data supported in a compact radial interval away from zero. The strong bounds below extend the operator to $L^a$ for every pair on the line, and since these extensions agree on common data, real interpolation defines the operator on Lorentz spaces as well. This matters for $u=\infty$, where our special data are not dense. We follow Nicola \cite[Section 2]{Nicola}.
Write $g_r=g(r\,\cdot)$ for the data on the slice at height $r$. The conical extension
is the Fourier transform in $r$, up to reflection, of the function
$r^{n-2}E_\Sigma g_r(rx)$, extended by zero for $r<0$.
The Hausdorff--Young inequality in Lorentz spaces and the interchange inequality
\cite[(2.2), Lemma 2.1]{Nicola} bound its $L^q_{x,t}$ norm by
\[
 C\|r^{n-2}E_\Sigma g_r(rx)\|_{L^{q',q}_r L^q_x}
 \lesssim \big\|r^{n-2-n/q}\|g_r\|_{L^a(\Sigma)}\big\|_{L^{q',q}_r},
\]
where the second step is the strong bound on the patch.
Write $1/\alpha=1/q'-1/a$, which is positive by \eqref{eq:knapp}. Also by \eqref{eq:knapp},
\[
 n-2-\frac nq=\frac{n-2}a-\frac1\alpha .
\]
Since the factor $r^{-1/\alpha}$ belongs to $L^{\alpha,\infty}$ and $a<q$, we can bound the last expression by $C\|g\|_{L^a(r^{n-2}dr\,d\sigma)}$ with H\"older's inequality in Lorentz spaces. This is the strong bound on the entire cone, and interpolation along the line gives
the Lorentz bounds as before.

It remains to show that $u\le w$ is necessary. For this we superpose caps of many different sizes and move their outputs apart. The details are in
Appendix~\ref{app:lorentz}. This completes the proof of Theorem~\ref{thm:knapp}.

\subsection{The full range}

\begin{proof}[Proof of Theorem~\ref{thm:stein}]
Let $q>\frac{2n}{n-1}$ and $q\ge\frac{n+1}{n-1}a'$. If $q=\infty$, then
$|E_\Sigma g|\le\|g\|_1\le C\|g\|_a$ because $\Sigma$ has finite area. If $q<\infty$, let $a_q$ be the
exponent that belongs to $q$ in \eqref{eq:knapp}. Our assumption says that $a\ge a_q$. By
Theorem~\ref{thm:knapp} and H\"older's inequality,
\[
 \|E_\Sigma g\|_q\le C\|g\|_{L^{a_q}(\Sigma)}\le C'\|g\|_{L^a(\Sigma)} .
\]

Now let $\Sigma$ have nonempty relative interior. If $g$ is a nonzero, nonnegative smooth
function with small support in the interior, then by stationary phase $|E_\Sigma g(x)|\ge c|x|^{-(n-1)/2}$
for all large $x$ in an open cone of directions, namely those normal to $\Sigma$ at points where $g>c_0$ for a small $c_0>0$.
This function is not in $L^q$ when $q\le\frac{2n}{n-1}$. If $g$ is the indicator function of a cap of
radius $r$ in the interior, then $|E_\Sigma g|\ge cr^{d}$ on a box of
volume $cr^{-d-2}$, so a bound from $L^a$ to $L^q$ implies
$r^{d-(d+2)/q}\le Cr^{d/a}$ for all small $r$. Letting $r\to0$ we get $\frac{d+2}q\le\frac d{a'}$, that is, $q\ge\frac{n+1}{n-1}a'$.
\end{proof}

\section{Critical square functions: the proof in outline}\label{sec:setup}

We now turn to Theorem~\ref{thm:main} and prove the critical estimate first for waves that are periodic in space, where all sums over frequencies are finite.

\begin{theorem}\label{thm:periodic}
On any fixed cubic torus, with any orientation of the period lattice,
the estimate in Theorem~\ref{thm:main}(a) holds at $r=p$ with
loss $C_\eta h^{-C_n\eta}$ for $0<\eta<1/8$, even for cap radii
$C h^{1/2-\eta}$ with the original separation. Here $C_n$ is
dimensional. The prefactor may depend on the period, phase, compact
patch, $\eta$ and support constants.
\end{theorem}

Later we use only cap radii $C\sqrt h$; the larger ones cost a factor $h^{-C\eta}$, which is within the claimed loss. The proof occupies this section and the next four, and we begin with a sketch of its two main ideas. Most ingredients are known. The heuristic for the critical exponent comes from \cite[Section 1.4]{OAI}, the comparison of two energies is due to Temur \cite[Section 4]{Temur} for round cones, and the reduction to polynomial phases follows Chen \cite[Section 6.3]{Chen}. Chen also controls the errors for the energy of one coherent wave with a general phase. The new part is this control for both energies at once, each relative to its own density.

\subsection{Why the critical exponent appears}
Let $G(T,X)$ be a wave with frequencies of size $1/h$. We add auxiliary variables to space and time. One of them is a complex
number $\tau$ next to the time $T$, and its modulus $s=|\tau|$ sets the width of a Gaussian average, about $(hs)^{1/2}$ in space and $(h/s)^{1/2}$ in direction. Let $\mu$ be the
squared modulus of the averaged wave. When $s$ is close to $h$, the quantity $(hs)^d\mu$ is comparable to $|G|^2$, up to powers of $s/h$. When $s$ has order one, the average separates the directions of the wave.
For each fixed $(T,\tau)$ we solve a Dirichlet problem in the remaining variables, with a large parameter $\lambda$,
\[
 \det(B+\mathcal H u)=\lambda\mu,\qquad u=0\ \text{on the boundary},
\]
where $\mathcal H u$ is an $n\times n$ matrix of second derivatives of $u$ and $B$ is a background matrix of rank one and size $\lambda$. The background
takes up one of the $n=d+1$ directions. In the other $d$ directions the determinant is of size $(|u|/h^2)^d$, because for $s$ close to $h$ both the
density $\mu$ and the width of the domain in the auxiliary directions have the scale $h$. This suggests that $|u|\approx h^2\mu^{1/d}$, and then the energy of the solution satisfies
\[
 F\approx\int(-u)\mu\approx h^2\int\mu^{1+1/d}\approx h^2\int|G|^{p},\qquad\text{since}\quad 1+\frac1d=\frac n{n-1}=\frac p2 .
\]
In the last step the factor $(hs)^{-n}$ from $\mu^{1+1/d}$ cancels the volume of the auxiliary variables, up to powers of $s/h$.
So the $L^p$ norm at the critical exponent is an energy.

The matrices are quaternionic, because each coordinate of the wave has one real variable and one complex auxiliary variable. These are
three real slots per index, and they fit into the units $1,\mathbf i,\mathbf j$. The determinant of the quaternionic Hessian has
divergence-free cofactors, as in the real and the complex case, and this allows us to integrate by parts.

\subsection{The route of the proof}
We use two energies. The \emph{coherent} energy $F_c$ belongs to the density of the whole sum $G=\sum_\theta G_\theta$. The \emph{diagonal} energy $F_d$ belongs
to the sum of the densities of the separate pieces $G_\theta$. Both are functions of the three real variables $z=(T,\tau)$, and we will see that both are almost
superharmonic. Put $b=h^{1-\epsilon}$ with a small $\epsilon>0$, and let $S_g=(\sum_\theta|g_\theta|^2)^{1/2}$ be the square function of the initial data $g_\theta=G_\theta(0)$. If we write $\lessapprox$ for
inequalities that lose at most small powers of $1/h$, the proof is the chain
\begin{equation}\label{eq:route}
 \int_{-1}^1\|G(T)\|_p^p\,dT
 \ \lessapprox\ b^{-4}\!\!\!\int_{\substack{|T|\le1\\ 2b<s<3b}}\!\!F_c
 \ \lessapprox\ b^{-2}\!\int_{\mathcal A}F_c
 \ \lessapprox\ b^{-2}\!\int_{\mathcal A}F_d
 \ \lessapprox\ b^{-2}\!\!\sup_{s>b,\,|z|\lesssim b}\!\!F_d
 \ \lessapprox\ \|S_g\|_p^p ,
\end{equation}
where $\mathcal A$ is a band at a fixed height $s\sim1$. Figure~\ref{fig:route} shows the regions. At the two ends of \eqref{eq:route} we compare an energy with an $L^p$ norm, as in the heuristic above, and the steps next to them move an almost superharmonic function between small heights and the band. Only in the middle do we compare the whole sum with the separate pieces: at height one the Gaussian average is so wide that few caps contribute at any point, and we can bound $F_c$ by $F_d$ there up to a small power of $1/h$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=2.55cm,y=2.3cm,font=\small,>=stealth]
\draw[ink,->] (-2.35,0) -- (2.45,0) node[right] {$T$};
\draw[ink,->] (0,0) -- (0,1.36) node[above] {$s=|\tau|$};
\fill[priorfill] (-2,0.72) rectangle (2,1.08);
\draw[provedprior] (-2,0.72) rectangle (2,1.08);
\node at (-1.42,0.9) {band $\mathcal A$};
\fill[excludedfill] (-1,0.2) rectangle (1,0.3);
\draw[excluded] (-1,0.2) rectangle (1,0.3);
\begin{scope}
 \clip (-0.5,0.1) rectangle (0.5,0.6);
 \fill[provednew!75] (0,0) circle[radius=1.02cm];
\end{scope}
\draw[ink,densely dotted] (-2.2,0.1) -- (2.05,0.1);
\node[anchor=west] at (2.05,0.115) {$s=b$};
\draw[excluded,very thick,->] (-0.78,0.33) -- (-0.78,0.69) node[midway,left] {$F_c$};
\draw[provednew,very thick,->] (0.72,0.69) -- (0.34,0.4) node[midway,right=7pt] {$F_d$};
\draw[ink,very thick,->] (-0.7,0.8) -- (0.65,0.8);
\node[fill=priorfill,inner sep=1.5pt] at (0,0.94) {few caps: $F_c\lessapprox F_d$};
\node[excluded!85!black,anchor=west] at (1.03,0.26) {the wave, $|T|\le1$};
\node[provednew,anchor=north] at (0,-0.03) {initial data};
\end{tikzpicture}
\caption{The route \eqref{eq:route} in the variables $(T,s)$. The coherent energy on the thin red strip controls the wave on the time interval. We go up to the band, change from the coherent to the diagonal energy there, and come down to the initial time.}
\label{fig:route}
\end{figure}

For the light cone the energies come from a divergence-free matrix field and are superharmonic up to an exponentially small flux
through the boundary \cite[(5.3)]{OAI}, \cite[(4.4)]{Temur}. For a general phase we need a matrix field with small divergence, and we have to bound the error terms by the energies themselves.
Sections~\ref{sec:current} and~\ref{sec:energy} treat these two points.

\subsection{Reduction to polynomial phases}
The construction in Section~\ref{sec:current} needs a phase that extends to complex arguments, so we replace the smooth phase by a polynomial. Let $\epsilon=\eta/4$, and cover the patch by $O(h^{-d\epsilon})$ angular balls of radius $h^\epsilon$. If we assign each cap center to exactly one of them, then each cap lies in a constant enlargement of its ball, and we can rotate each group of caps so that its ball is centered at the last axis. (This rotates the spatial period lattice as well, which is why Theorem~\ref{thm:periodic} allows any orientation.) We write
\[
 \xi=\kappa(v,1),\qquad \kappa>0,\qquad k=h\kappa\asymp1,\qquad
 |v|\lesssim h^\epsilon .
\]
If we subtract a linear form from $\varphi$, then the output is merely translated at
each time. We may therefore write the normalized symbol as
$\kappa f_{\rm sm}(v)$ (sm for smooth) with $f_{\rm sm}(0)=0$ and
$\nabla f_{\rm sm}(0)=0$. By homogeneity and compactness, the Hessian of
$f_{\rm sm}$ is uniformly positive definite on a small fixed ball of slopes $v$.

Now let $f$ be the Taylor polynomial of $f_{\rm sm}$ at zero of degree $m$,
where $(m+1)\epsilon>5n+5$. For $|t|\le1$ the wave multiplier changes by at most
$O(h^{(m+1)\epsilon-1})$ at each frequency when we replace $f_{\rm sm}$ by $f$. Each cap
contains $O(h^{-n})$ frequencies, and there are $O(h^{-d/2})$ caps. By
Cauchy--Schwarz, Parseval and the bounded volume of the torus, the
error in the sum is therefore bounded in $L^\infty$ by
\[
 C h^{(m+1)\epsilon-1-n/2-d/4}
 \Big\|\Big(\sum_\theta|g_\theta|^2\Big)^{1/2}\Big\|_p ,
\]
where $g_\theta$ are the periodic inputs. This is negligible.

Since the centers of the balls and the rotations vary in compact sets, for fixed $\epsilon$ the polynomials $f$ have bounded coefficients, and their Hessians at zero have a uniform positive lower bound. By the holomorphic inverse function theorem there is a common complex ball on which $(\nabla f)^{-1}$ exists, and on a smaller ball every fixed number of its derivatives is uniformly bounded. The radii of both balls may depend on $\epsilon$ but not on $h$, and we work on such a smaller ball below.

\section{A tangent current for curved phases}\label{sec:current}

In this section we attach to a wave a positive matrix field $A_0$, the current, with three properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item Its time component is the squared modulus of a Gaussian average of the wave.
\item It is tangent to the level sets of a holomorphic function $\Phi$. Then it does not see the background, which is a large multiple of $|\Phi|^2$.
\item Its divergences are small.
\end{enumerate}
For the quadratic phase $|v|^2/2$, which describes the light cone in suitable coordinates, the current of \cite{OAI} has these properties and is exactly divergence free. For a general
phase Chen \cite[Section 3]{Chen} keeps (i) and (ii) and makes the divergences small, with a current that is built from secant averages of the gradient of the phase.
We use a variant with midpoints, for which the divergences have an explicit structure. The angular average in
Section~\ref{sec:averaging} is new and uses this structure.

We use the three real slots and the quaternionic conventions of
\cite[Sections 2--3]{OAI}. The auxiliary complex plane is
$\mathbb C_{\mathbf k}=\mathbb R+\mathbf k\mathbb R$, where
$\mathbf i\mathbf j=\mathbf k$. Write
$e_0=1,e_1=\mathbf i,e_2=\mathbf j$. For a quaternionic Hermitian matrix $A$,
the associated real tensor has the entries
\[
 A^{\mathbb R}_{\mu\alpha,\nu\beta}
 =\operatorname{Re}(\overline{e_\alpha} A_{\mu\nu}e_\beta).
\]
Divergences below act on this real tensor in all $3(n+1)$ variables.
The three coordinates over the time index are $T,\operatorname{Re}\tau,
\operatorname{Im}\tau$. Write $(P,Z)\in\mathbb C_{\mathbf k}^{d}
\times\mathbb C_{\mathbf k}$ for the auxiliary spatial coordinates.
The three coordinates over the $j$th space index are $X_j,\operatorname{Re}P_j,\operatorname{Im}P_j$ for $j\le d$, and
$X_n,\operatorname{Re}Z,\operatorname{Im}Z$ for $j=n$. This fits the units, since $(x+\mathbf ky)\mathbf i=x\mathbf i+y\mathbf j$ for real $x,y$.
Set
\[
 s=|\tau|,\qquad b=h^{1-\epsilon},\qquad e=\tau/s,\qquad
 \iota_e(x+iy)=x+e\mathbf i y\quad(x,y\in\mathbb R).
\]
The map $\iota_e$ is a real-linear isometry. It
converts the ordinary complex plane of Fourier coefficients into a plane in the quaternions.

On our chart let $f$ be the real analytic phase in slope coordinates, and put
$H(v)=D^2 f(v)>0$. We define $L$ by
\[
 L(\nabla f(v))=f(v)-v\cdot\nabla f(v),\qquad\text{so that}\qquad
 \nabla L(\nabla f(v))=-v .
\]
For complex arguments we use the holomorphic extension of $L$ and the bilinear dot product.
With $W=P/\tau$ and $\Phi=Z-\tau L(W)$, put
\begin{align}
 V_v&=\left(1,\frac{W+\nabla f(v)}2,
          L(W)+\frac12\nabla L(W)\cdot(\nabla f(v)-W)\right)^{t},\label{eq:Vv}\\
 m_{\kappa,v}&=(\kappa/s)^{d/2}
 \exp\left(-\frac{\kappa s}{2}
     (W-\nabla f(v))^* H(v)^{-1}(W-\nabla f(v))\right).\label{eq:mv}
\end{align}
The star in the exponent denotes the conjugate transpose. For the individual
modes
\[
 U_{\kappa,v}=c_{\kappa,v}\exp\big(i\kappa(-Tf(v)+X'\cdot v+X_n)\big)
\]
of a finite sum we define $B_{\kappa,v}=m_{\kappa,v}U_{\kappa,v}$ and
\[
 \chi=\sum_{\kappa,v} V_v\,\iota_e(\overline{B_{\kappa,v}}),\qquad
 A_0=\chi\chi^* .
\]
The order and the conjugation matter here. In real components, each
summand is
\[
 V_v\big(\operatorname{Re} B_{\kappa,v}
        -e\mathbf i\operatorname{Im} B_{\kappa,v}\big).
\]
This is the conjugated-mode convention of
\cite[(2.1), (2.6), (2.14)]{OAI} and \cite[(3.4)]{Chen}.
In particular $\chi_T=\iota_e(\overline{\sum B_{\kappa,v}})$, and therefore
\[
 (A_0)_{TT}=\Big|\sum B_{\kappa,v}\Big|^2 .
\]
When $f(v)=|v|^2/2$ we have $L(W)=-W\cdot W/2$, and the last component of $V_v$ is $-W\cdot v/2$.
In this case the lift is exactly the null-coordinate current of
\cite[Proposition 2.2]{OAI}. For other phases the first component $1$ of $V_v$ gives property (i), and the last component is
chosen so that $(\partial\Phi)V_v=0$, which is property (ii).

\begin{proposition}[Estimates before angular averaging]\label{prop:current}
Let $s\in[b,3]$, $\delta=(h/s)^{1/2}$, $\ell=\log(1/h)$ and
$\nabla f(v_0)=\operatorname{Re}W$. Work on the fixed small chart, with
$k=h\kappa$ in a fixed compact subinterval of $(0,\infty)$ and
$\sum|c_{\kappa,v}|^2\le 1$ on the frequency lattice of a fixed torus.
The tensor $A_0$ is positive semidefinite and $(\partial\Phi)A_0=0$.

Let $\mathcal D_j A_0$ denote any time component of
$\operatorname{div} A_0^{\mathbb R}$ for $j=1$, or
$\operatorname{div}\operatorname{div} A_0^{\mathbb R}$ for $j=2$.
At each evaluation point $s^j\mathcal D_j A_0$ is, up to $O_N(h^N)$
for every $N$, a sum of real bilinear terms
\begin{equation}\label{eq:pair-defect}
 \sum_{a,a'} D_{a,a'}\,B_a^{(r)}B_{a'}^{(r')},
 \qquad a=(\kappa,v),\quad a'=(\kappa',v'),
 \quad r,r'\in\{\operatorname{Re},\operatorname{Im}\},
\end{equation}
where the superscripts denote components. There are a bounded number of
such sums. Each symbol $D$ has a smooth extension in
$(k,(v-v_0)/\delta,k',(v'-v_0)/\delta)$ with
\[
 \|D\|_{C^M}\le C_M\delta(1+\ell)^{C_M}
 \qquad(M\ge 0).
\]
The support has both scaled slopes and $|\operatorname{Im}W|/\delta$
bounded by $2\ell$, with radial variables in a fixed compact subinterval
of $(0,\infty)$. For any smooth real function $g=g(\Phi/b)$,
$\mathcal D_j(g A_0)=g\mathcal D_j A_0$ exactly.
\end{proposition}

The proof is in Appendix~\ref{app:current}. Here is the idea. Near a point where $\operatorname{Re}W=\nabla f(v_0)$ the Gaussians select slopes with $|v-v_0|\lesssim\delta\ell$, and after a linear change of variables that normalizes this range, the phase becomes a perturbation of size $O(\delta(1+\ell)^{C})$ of the quadratic phase $|y|^2/2$. Since both divergences vanish for the quadratic phase, the coefficients of the divergences for $f$ have the size of the perturbation.

\subsection{Averaging angular modulations}\label{sec:averaging}

The bound in Proposition~\ref{prop:current} is relative to the individual modes $B_a$, but we need one relative to a density of the whole sum. Since $|\sum B_a|^2$ itself can vanish at points where the errors do not, we replace it by a positive average that controls errors localized to a shrinking angular patch. Write
$\langle y\rangle=(1+|y|^2)^{1/2}$.
Throughout this subsection the scaled frequencies
\[
    k=h\xi_n,\qquad v=\xi'/\xi_n
\]
range over a fixed compact subset of $(0,\infty)\times\mathbb R^d$,
where $d=n-1$, $p=2n/d$ and $0<h<1$. For $0<\rho<1/4$ set
$\beta=1-\rho$ and define
\begin{equation}\label{eq:angular-weight}
    d\nu_h(a)=d\delta_0(a)+w_h(a)\,da,\qquad
    w_h(a)=\langle a\rangle^{-d-\beta}\langle h^2a\rangle^{-4},
    \qquad a\in\mathbb R^d .
\end{equation}
Here $\delta_0$ is the unit point mass at zero. The mass of $\nu_h$ is
bounded independently of $h$. At fixed auxiliary parameters, let
$U_\xi$ be arbitrary scalar mode coefficients, possibly including
a Gaussian and a time phase. On a spatial torus put
\begin{equation}\label{eq:angular-density}
 U_a(X)=\sum_\xi U_\xi e^{iX\cdot\xi+ia\cdot v},
 \qquad
 \mathcal M_h[U](X)=J_h*_X\int |U_a|^2\,d\nu_h(a).
\end{equation}
The sum runs over the dual lattice in the indicated patch.
We use the periodized probability kernel
$J_h$ of $C_n h^{-n}\langle X/h\rangle^{-M}$, $M=2n+4$.
The estimates are uniform in the lattice and its orientation. In
Euclidean space we use Fourier integrals and the unperiodized kernel.

Two waves already show what the average does. Suppose that two modes have the values $B$ and $-B$ at some point, and that their slopes $v,v'$
have distance $\delta=(h/s)^{1/2}$. The density of their sum vanishes at this point, but the errors in Proposition~\ref{prop:current} can have size $\delta|B|^2$.
After modulation and averaging in $a$ the density becomes
\[
 |B|^2\int\big|1-e^{ia\cdot(v-v')}\big|^2\,d\nu_h(a)\ \sim_\rho\ \delta^{\beta}|B|^2 .
\]
Hence the relative error is $\delta^{1-\beta}=\delta^\rho$, which is small. This is the reason for the condition $\beta<1$.

For a symbol $D(k,v,\widetilde k,\widetilde v)$, we write
$\mathcal B_a[U,V]$ for the product $U_a V_a$ with its double
sum weighted term by term by $D$. Either factor may independently
be conjugated, and it then keeps its original frequency labels in $D$.

\begin{proposition}\label{prop:averaging}
The average satisfies the following two bounds.
\begin{enumerate}
\item For coefficients of a spatial input $f$ in the fixed patch,
\begin{equation}\label{eq:angular-input}
 \left\|\int |f_a|^2\,d\nu_h(a)\right\|_{p/2}
 \ \le\ \int\|f_a\|_p^2\,d\nu_h(a)
 \ \lesssim_\rho\
 \begin{cases}
 h^{-2\rho}\|f\|_p^2 & n=2,\\
 \|f\|_p^2 & n\ge3 .
 \end{cases}
\end{equation}
This also bounds $\|\mathcal M_h[f]\|_{p/2}$, and pointwise
$\mathcal M_h[f]\ge J_h*|f|^2$.
\item Let $h^2\le\delta\le 1$ and $R\ge1$. In the variables
$(k,u,\widetilde k,\widetilde u)$ with
$v=v_0+\delta u$ and $\widetilde v=\widetilde v_0+\delta\widetilde u$,
suppose the symbol is supported in fixed compact $k,\widetilde k$
intervals and $|u|,|\widetilde u|\le 2R$. Suppose its derivatives
of orders zero through $4N$ in these variables are bounded by $A$,
where $N=4n+12$. Then
\begin{equation}\label{eq:angular-error}
 J_h*_X\int|\mathcal B_a[U,V]|\,d\nu_h(a)
 \ \lesssim_\rho\
 A R^{2d}\delta^{-\beta}
 \mathcal M_h[U]^{1/2}\mathcal M_h[V]^{1/2}.
\end{equation}
The estimate includes finite real bilinear combinations of the two
complex modes, with the sum of the corresponding bounds.
\end{enumerate}
\end{proposition}

The proof is in Appendix~\ref{app:averaging}. The weight has to balance two demands. When we apply the second bound we need $\beta<1$, as in the example, because the symbols in
Proposition~\ref{prop:current} have size $\delta$. For the first bound we note that on the fixed patch of frequencies a modulation by $e^{ia\cdot v}$ has norm at most $C\langle a\rangle^{1/n}$ on $L^p$, so
a weight of size $|a|^{-d-\beta}$ should have $\beta>2/n$. For $n\ge3$ there is room for both demands. For $n=2$ they exclude each other. We then keep $\beta<1$ and cut the weight off at $|a|\sim h^{-2}$, and this costs the harmless factor $h^{-2\rho}$.

We will use the second bound with $\delta=(h/s)^{1/2}$, $R=\log(1/h)$ and
$b=h^{1-\epsilon}\le s\le3$. The hypothesis on
$\delta$ then holds for small $h$. If $A\lesssim s^{-j}\delta R^C$, as in
Proposition~\ref{prop:current}, then
the coefficient in \eqref{eq:angular-error} is at most
\[
 C' s^{-j}\delta^\rho R^{C+2d}
       \ \lesssim_{\epsilon,\rho,C}\ s^{-j}h^{\epsilon\rho/4}.
\]
This is a positive power saving for each fixed $\epsilon,\rho>0$.

\section{Propagation through an annulus with drift}\label{sec:drift}

The energies in the next section are functions of the three real variables $z=(T,\tau)\in\mathbb R\times\mathbb R^2$, and they are superharmonic up to a small drift. Here we compare any such function on a thin cylinder with its values at a fixed positive radius, in both directions; because we can afford an arbitrarily small power of the inner radius $b=h^{1-\epsilon}$, tests with explicit functions suffice. Sharper comparisons of this kind are in \cite[Section 6]{OAI}, \cite[Lemma 11]{Temur} and \cite[Section 5]{Chen}.

Write $s=|\tau|$ and $R=|z|$. Integrals without a measure in this
section use $dz$. Suppose that $F\ge0$ is smooth for $b<s<3$ and satisfies
\begin{equation}\label{eq:weak-drift}
 \int F\Delta\eta\le \zeta\int F(s^{-1}|\nabla\eta|+s^{-2}\eta)
 \qquad(0\le\eta\in C^\infty_c(\{b<s<3\})).
\end{equation}
This holds, for example, if $\Delta F\le\operatorname{div}(F\vec\beta)+cF$ with a vector field $|\vec\beta|\le\zeta/s$ and a function $|c|\le\zeta/s^2$, as we see when we integrate by parts. The field $\vec\beta$
is the drift. The weak form \eqref{eq:weak-drift} has the advantage that no derivative of the drift appears.

\begin{lemma}\label{lem:drift}
Fix $0<\alpha<1/16$. There are $0<s_*<1/4$, $C>4$ and
$\zeta_*>0$, depending only on $\alpha$, for which the following
holds when $b>0$ is sufficiently small and $\zeta\le\zeta_*$.
Write $\mathcal A=\{|T|\le2,\ s_*\le s\le2s_*\}$. Then
\begin{align}
 b^{-2}\int_{|T|\le1,\,2b<s<3b}F
 &\lesssim_\alpha b^{-\alpha}\int_{\mathcal A}F,
 \label{eq:driftout}\\
 \int_{\mathcal A}F
 &\lesssim_\alpha b^{-8\alpha}
     \sup_{\{s>b,\,R\le Cb\}} F .\label{eq:driftin}
\end{align}
\end{lemma}

We prove the lemma in Appendix~\ref{app:drift} by inserting two explicit test functions into \eqref{eq:weak-drift}. For the first bound we use essentially $s^\alpha$ with cutoffs. For the
second bound we use a function that behaves like $s^\alpha R^{-1-8\alpha}$, which is close to the Green function $R^{-1}$ of the Laplacian in three dimensions. For $s>0$ the Laplacian of our function is positive. After the cutoffs a negative
part remains only in $R\le Cb$.

\section{The two energies}\label{sec:energy}

We adapt the determinant energy of \cite[Sections 3--5]{OAI} and use coherent and diagonal densities as in \cite[Sections 4--5]{Temur}. Later we will compare the two energies on a band of radii. We keep the angular average inside each density, and the main difference from the exactly conserved case is the estimate for the two error terms in \eqref{eq:adjoint-identity} below. Apart from the calculus of quaternionic matrices we take three facts from \cite{OAI} and \cite{Chen}: the solution of the Dirichlet problem
in Section~\ref{sec:adjoint} with its comparison principle, the relations \eqref{eq:Fsize} for its energy, and the balance law \eqref{eq:adjoint-identity}. Table~\ref{tab:symbols} collects the notation.

\begin{table}[t]
\centering
\caption{The notation of Sections~\ref{sec:energy} and~\ref{sec:compare}. The definitions are in Section~\ref{sec:energy}, except that of $\delta$, which is from Proposition~\ref{prop:current}.}
\label{tab:symbols}
\small
\begin{tabular}{@{}ll@{}}
\toprule
$z=(T,\tau)$, $s=|\tau|$ & time and its complex companion, $b<s<3$\\
$X$ & space, on a torus\\
$P=\tau W$, $Z=\tau L(W)+bQ$ & complex auxiliary variables, $|W|<w_0$ and $|Q|<\frac1{10}$\\
\midrule
$h$ and $b=h^{1-\epsilon}$ & wavelength and smallest radius $s$\\
$\delta=(h/s)^{1/2}$ & range of slopes seen by the Gaussian at height $s$\\
$\lambda=h^{-40n}$ and $h^{50n}$ & factors in front of the background and of the regularizer\\
\midrule
$A$ and $\mu=A_{TT}$ & current (averaged and regularized) and its density\\
$u\le0$ and $F$ & potential, solution of a Dirichlet problem with density $\mu$, and its energy\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Geometry and notation}
We work on the spatial torus of Theorem~\ref{thm:periodic}. The initial functions $g_\theta$ have frequency supports as there, in a single slope ball $|v|\le C h^\epsilon$
on the analytic chart, with $f(0)=0$ and $\nabla f(0)=0$.
We normalize $\sum_\theta\|g_\theta\|_2^2=1$, and all constants may depend
on the fixed torus size. As before $b=h^{1-\epsilon}$, and $b<s<3$.
At fixed $z=(T,\tau)$ we use the fiber with variables
$Y=(X,P,Z)$. It is the product of the torus with the following domain in the imaginary
coordinates:
\[
 r=|W|^2/w_0^2+100|Q|^2-1<0,\qquad Q=\Phi/b,\quad
 P=\tau W,\quad Z=\tau L(W)+bQ .
\]
Here $w_0>0$ is a sufficiently small constant and $L$ is holomorphic
on a neighborhood of the closed $W$ ball, with bounded derivatives. While the bound on $W$ keeps us in the analytic chart, the bound on $Q$ confines $\Phi$ to the scale $b$. All complex derivatives of this chart use $\mathbb C_{\mathbf k}$.

We use the quaternionic Hessian $\mathcal H$ and gradient $\mathcal G$ of
\cite[Lemma 3.1]{OAI}. Explicitly,
\[
 \mathcal G_\mu=\sum_\alpha e_\alpha\partial_{\mu\alpha},\qquad
 (\mathcal H v)_{\mu\nu}
 =\sum_{\alpha,\beta}e_\alpha\overline{e_\beta}
 \partial_{\mu\alpha}\partial_{\nu\beta}v .
\]
With the real trace pairing
$A:B=\operatorname{Re}\operatorname{tr}(AB)$ this gives
$A:\mathcal H v=A^{\mathbb R}:D^2v$. A subscript $Y$ removes the time
row and column. We write $\det$ for the Moore determinant of a quaternionic Hermitian matrix, which is the
product of its real eigenvalues, counted with quaternionic multiplicity, and $\mathcal C$ for its cofactor. Thus
$\mathcal C(H):K$ is the derivative of $\det$ at $H$ in the direction $K$.
We use the cofactor restriction and zero-divergence identities of
\cite[Lemmas 3.2--3.3]{OAI}, see also \cite[(2.9) and Lemma 2.1]{Chen}.

Let $D_0=(W/w_0,10Q)$, and let $J$ be its complex Jacobian in the full
auxiliary coordinates. Then $\mathcal H r=4J^*J$ and $\mathcal G r=2J^*D_0\mathbf i$.
The quaternionic null line of $\mathcal H r$ is orthogonal to $\mathcal G r$ and annihilated
by $\partial\Phi$. The fiber Jacobian $\partial D_0/\partial(P,Z)$ is invertible, and its inverse has
norm $O(s)$ by the explicit formulas for $P$ and $Z$. Consequently
\begin{equation}\label{eq:fiber-bounds}
 \mathcal H_Y r\gtrsim s^{-2}I,\qquad
 (\mathcal G_Yr)(\mathcal G_Yr)^*\le\mathcal H_Y r,\qquad
 \det\mathcal H_Y r\asymp b^{-2}s^{-2d}.
\end{equation}
For the last relation we note that the complex Jacobian of $(W,Q)\mapsto(P,Z)$ is
$\tau^d b$. The imaginary volume is therefore $s^{2d}b^2\,dW\,dQ$,
with the same factor for integration against $\delta(r)$ in these
coordinates. As background we take $B_0=\lambda|\Phi|^2$ with the large constant $\lambda=h^{-40n}$.
Then $B=\mathcal H B_0=4\lambda(\partial\Phi)^*\partial\Phi$ has
rank one, and the nonzero eigenvalue of its spatial block is
comparable to $\lambda$ since $\partial_Z\Phi=1$.

\subsection{Currents and defects}
For each $a$ we replace the coefficients of each $g_\theta$ by their
modulations in \eqref{eq:angular-density}. The modulated scalar
is conjugated as a whole in the lift, so the angular exponential
inside $\iota_e$ is $\exp(-i a\cdot v)$. When we take the squared
time component, we recover exactly the squared modulus of the
positive-sign modulated sum. We form either the current $A_0$ of the
sum (the coherent case) or the sum of the currents $A_0$ of the separate $g_\theta$ (the diagonal case), and denote the
result by $A_a$. Fix a smooth $0\le\varpi\le1$ equal to one on
$|Q|\le 1/100$ and supported in $|Q|<1/20$. In either case set
\[
 A_w=\varpi(Q)J_h*_X\int A_a\,d\nu_h(a),\qquad
 A=A_w+h^{50n}\mathcal C(\mathcal H r),\qquad
 \mu=A_{TT}.
\]
Because the cofactor has its image in the null line above and its time entry is $\det\mathcal H_Y r$, we have $A\ge0$, $A:B=0$ and $\mu>0$. The added part is the same in both cases, and it gives $\mu\gtrsim h^{50n}$. At fixed $h$ we may take every derivative under the average, since the frequencies form a finite set and the modulations have modulus one.

Let $\mathcal D_j$ be as in Proposition~\ref{prop:current}. For either
current, uniformly on every fiber,
\begin{equation}\label{eq:relerr}
 |\mathcal D_j A|\le C s^{-j}h^{\epsilon\rho/4}\mu,\quad j=1,2.
\end{equation}
Without the average this can fail at points where the waves cancel. The bound follows from Propositions~\ref{prop:current} and~\ref{prop:averaging}, and we give the details in
Appendix~\ref{app:energy}.

\subsection{Adjoint energy identity}\label{sec:adjoint}
The energy is defined through the solution of a Dirichlet problem on each fiber. By
\cite[Theorem A.1]{OAI}, which is also \cite[Proposition 2.2]{Chen}, there is a unique smooth
solution $u$ up to the wall $r=0$, depending smoothly on $z$, with
\[
 M_u=\mathcal H_Y(B_0+u)>0,\qquad \det M_u=\lambda\mu,
 \qquad u|_{r=0}=0,\qquad u\le0.
\]
All hypotheses hold by \eqref{eq:fiber-bounds}, the smooth dependence
of the chart and $\det B_Y=0$, where the last relation uses $n\ge2$. Put
\[
 X_0=\int(-u)\mu\,dY,\quad
 F=X_0+\lambda^{-1}\int u\int_0^1\det M_{t u}\,dt\,dY.
\]
By \cite[Section 4.4 and Lemma 4.3]{OAI}, see also \cite[Section 2.4]{Chen},
\begin{equation}\label{eq:Fsize}
 \frac{n-1}{n+1}X_0\le F\le X_0,\qquad
 \frac{d}{dt}F(\mu_t)=\int(-u_t)\,\dot\mu_t\,dY
\end{equation}
for a smooth positive density family on a fixed fiber with fixed
background and solution $u_t$. These identities are spatial and
require no conservation of the current. They show in particular that $F$ is increasing in
its density. By integration of the logarithmic derivative they also give, as in \cite[Lemma 10]{Temur},
\[
 F(c\mu)\le c^{(n+1)/(n-1)}F(\mu)\qquad(c\ge1).
\]

Write $\mathfrak d=\operatorname{div} A^{\mathbb R}$, and $\mathfrak d_z$ for its three
time components. Let $\Xi\ge0$ be the matrix that we obtain from $\mathcal H(B_0+u)$ when we replace its
top-left entry by $c^*M_u^{-1}c$, where $c$
is the remaining part of its first column. For every compactly
supported smooth test $\eta$ in the time variables we have the following
form of Chen's exact balance law \cite[Proposition 2.4]{Chen}.
\begin{align}
 \int F\Delta\eta\,dz+\iint\eta A:\Xi\,dY\,dz
 &=\int\eta\,\mathcal W\,dz
   +\iint u(2\mathfrak d_z\cdot\nabla\eta+
              \eta\operatorname{div}\mathfrak d)\,dY\,dz,\label{eq:adjoint-identity}\\
 \mathcal W&=\int\delta(r)(u/r)(\mathcal G r)^* A_w\, \mathcal G r\,dY .\notag
\end{align}
Here $u/r$ denotes its smooth boundary value.

In Appendix~\ref{app:energy} we verify the signs and show that the flux $\mathcal W$ through the boundary is negligible,
\begin{equation}\label{eq:flux}
 \mathcal W=O_N(h^N)F\qquad\text{for all }N.
\end{equation}
For nonnegative tests $\eta$ we may drop the term $A:\Xi$ in \eqref{eq:adjoint-identity}. Then \eqref{eq:relerr},
\eqref{eq:Fsize} and \eqref{eq:flux} give \eqref{eq:weak-drift} with
$\zeta=O(h^{\epsilon\rho/4})$. So both energies satisfy the hypothesis of Lemma~\ref{lem:drift} when $h$ is small.

\section{The square function of the initial data}\label{sec:compare}

Let $F_c,F_d$ be the coherent and diagonal energies.
Write $G_\theta(T)=e^{-iT\kappa f(v)}g_\theta$ in multiplier notation,
$G(T)=\sum_\theta G_\theta(T)$, and
$S_g=(\sum_\theta|g_\theta|^2)^{1/2}$. We assume that the cap centers
are $c\sqrt h$-separated and that their radii are at most $C h^{1/2-\eta}$,
$0<\eta<1/8$. With $\alpha,\epsilon,\rho$ fixed as above, the notation
$h^{-O_n(\epsilon)}$ below means at most $C h^{-m_n\epsilon}$, and $h^{O_n(\epsilon)}$ means at least $C^{-1}h^{m_n\epsilon}$,
where $m_n$ depends only on $n$ and the constant may depend on the
fixed parameters and phase. This distinction matters because the
analytic chart is chosen using $\epsilon$.

\begin{lemma}\label{lem:comparison}
For the band $\mathcal A$ and constant $C$ of Lemma~\ref{lem:drift},
the following hold for sufficiently small $h$:
\begin{align}
 F_c&\lesssim h^{-O_n(\eta)} F_d &&(z\in\mathcal A),\label{eq:middle}\\
 F_d&\lesssim b^2 h^{-O_n(\epsilon)-p\rho}\|S_g\|_p^p
      &&(s>b,\ R\le Cb),\label{eq:initial}\\
 F_c&\gtrsim b^2 h^{O_n(\epsilon)}\|G(T)\|_p^p
      &&(2b<s<3b).\label{eq:final}
\end{align}
\end{lemma}

The first bound compares the two energies at a fixed height, while the other two connect them to the initial data and to the wave.

\begin{proof}
We begin with \eqref{eq:middle}. On $\mathcal A$ we retain those caps that meet
$|v-v_0|\le\sqrt h\log(1/h)$, where $\nabla f(v_0)=\operatorname{Re}W$.
By packing, their number is at most $C_\eta h^{-d\eta}$ for small $h$.
All omitted terms in the time row are $O_N(h^N)$ for every $N$, because of
the Gaussian and $s\ge s_*$, and this is uniform in the modulation.
Cauchy--Schwarz, the positive average and the common regularizer
therefore give
\[
 \mu_c\le C h^{-d\eta}\mu_d .
\]
Now \eqref{eq:middle} follows from the monotonicity and the scaling bound after \eqref{eq:Fsize}.

The proofs of \eqref{eq:initial} and \eqref{eq:final} make the heuristic $|u|\approx h^2\mu^{1/d}$ of
Section~\ref{sec:setup} precise. We bound $|u|$ by explicit barriers, from above on the whole fiber and from below on balls of radius $ch$. The details are in Appendix~\ref{app:comparison}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:periodic}]
We first take the analytic chart. We apply \eqref{eq:driftout} to $F_c$,
then \eqref{eq:middle}, then \eqref{eq:driftin} to $F_d$.
With the other two bounds of Lemma~\ref{lem:comparison} this gives
\[
 \int_{-1}^1\|G(T)\|_p^p\,dT
 \lesssim b^{-9\alpha}
 h^{-O_n(\eta)-O_n(\epsilon)-p\rho}\|S_g\|_p^p .
\]
The normalization disappears by homogeneity. For a smooth phase, we group the caps according to a containing chart with slope radius $C h^\epsilon$, as described in Section~\ref{sec:setup}, where the Taylor replacement has a negligible error. We sum over the $O(h^{-d\epsilon})$ groups by the triangle inequality, with the full input square function for each of them, and choose $\epsilon=\rho=\alpha=\eta/4$ to obtain the claimed dimensional multiple of $\eta$ in the exponent.
When $h$ is bounded away from zero, the numbers of frequencies and of
pieces are bounded, so the result follows for finite Fourier sums.
\end{proof}

\section{From periodic waves to cones and hypersurfaces}\label{sec:transfer}

We now deduce Theorem~\ref{thm:main} from Theorem~\ref{thm:periodic}: we remove the period, pass from free waves to functions with Fourier support near the cone and to hypersurfaces, and interpolate down to exponents below $p$.

The phase $\varphi$, the group $U(t)$ and the exponent $p$ are those of Theorem~\ref{thm:main}. We work
on a compact conic subpatch with $c\le h|\xi|\le C$.
Fix directions $\omega_\theta$ separated by $c_0\sqrt h$, allowing
a bounded number of such families. The spatial caps and the
corresponding space-time sectors are
\begin{align*}
 P_\theta&=\{\xi:\ c\le h|\xi|\le C,\
       |\xi/|\xi|-\omega_\theta|\le C_0\sqrt h\},\\
 \Gamma_\theta&=\{(\xi,\lambda):\ \xi\in P_\theta,\
                   |\lambda+\varphi(\xi)|\le C_0\}.
\end{align*}
The constants in these definitions can be enlarged by fixed factors,
with the resulting supports still in the chart. Write
$S(f)=(\sum_\theta|f_\theta|^2)^{1/2}$ for a family of functions.

\begin{proposition}\label{prop:transfer}
For every $\gamma>0$ and arbitrary Schwartz families with
$\operatorname{supp}\widehat f_\theta\subset P_\theta$ and
$\operatorname{supp}\widehat g_\theta\subset\Gamma_\theta$ one has
\begin{align}
 \left\|\sum_\theta U(t)f_\theta\right\|_{L^p(\mathbb R^n\times[-1,1])}
  &\lesssim_\gamma h^{-\gamma}\|S(f)\|_{L^p(\mathbb R^n)},
       \label{eq:free-transfer}\\
 \left\|\sum_\theta g_\theta\right\|_{L^p(\mathbb R^{n+1})}
  &\lesssim_\gamma h^{-\gamma}\|S(g)\|_{L^p(\mathbb R^{n+1})}.
       \label{eq:sector-transfer}
\end{align}
\end{proposition}

We prove this in Appendix~\ref{app:transfer}. For \eqref{eq:free-transfer} we
use that waves travel with bounded speed. On a unit cube the output for
$|t|\le1$ depends on the data in a fixed ball, up to negligible errors, so
we can cut the data off to this ball and extend them periodically. For
\eqref{eq:sector-transfer} we use the actual time slices
of $g_\theta$ as initial data, as in \cite[Lemma 16]{Temur}. Our version needs only the fixed time interval of Theorem~\ref{thm:periodic}. On a time interval of length one, a function $g$ with Fourier support near the cone differs from a free wave only by factors $e^{iuv}$ with $|v|\le C_0$ in frequency, and polynomials in $u$ approximate these factors well. With a polynomial kernel $H_m$ on $[-1,1]$ of degree $m\sim\log(1/h)$ we can therefore recover $g(t)$ from the free waves that start at the slices $g(t-u)$, $|u|\le1$:
\[
 g(t)=\int_{-1}^1 H_m(u)U(u)g(t-u)\,du+\text{negligible}.
\]
We then apply \eqref{eq:free-transfer} to each slice.

\subsection{Cones and affine sections}\label{sec:sections}
If we dilate the frequencies by $h$, then \eqref{eq:sector-transfer} becomes a statement on a fixed annulus, with thickness $O(h)$ and angular width $O(\sqrt h)$. A fixed invertible affine change of the frequency variables only induces a common modulation and a linear change of the physical coordinates, so it preserves the inequality.

\emph{General cones.}
Take a smooth cone away from its vertex whose curvature is definite in the $n-1$ directions transverse to the rays. Near any point we project along a direction transverse to the tangent plane and choose the sign of the last coordinate so that the cone becomes a graph $\lambda=-\varphi(\xi)$ with $D^2\varphi$ positive definite on $\xi^\perp$, as above. This is possible because the Hessian of the graph function represents the second fundamental form up to a nonzero scalar, and $\varphi$ is homogeneous of degree one because the cone is invariant under dilations. Directions in the projected patch are locally bi-Lipschitz coordinates for the rays, so finitely many such charts cover any compact truncated portion of the cone. We assign each sector by its center to a smaller chart, so that fixed enlargements stay in the larger charts for small $h$, and the sum of the finitely many estimates costs only a constant.

\emph{Sections.}
Now we cut the cone by an affine hyperplane transverse to the rays and choose affine coordinates in which the section lies at last coordinate zero. Given caps in this section of tangential diameter $O(\sqrt h)$ and normal thickness $O(h)$ with centers separated at scale $\sqrt h$, we thicken every cap in the extra coordinate by the same interval $[-h,h]$. The points of these products have distance $O(h)$ from the cone, and their directions differ from the central ray by $O(\sqrt h)$, so the products lie in fixed enlargements of cone sectors; by transversality, their centers remain separated in ray coordinates on each compact chart. Let $f_\theta$ be functions with Fourier supports in the section caps. As in \cite[Section 8]{Temur}, we tensor each of them with the same nonzero Schwartz function of one variable whose Fourier transform is supported in $[-h,h]$, apply the estimate for the cone, and cancel the common $L^p$ norm from the two sides.

\emph{Hypersurfaces.}
Every compact smooth hypersurface patch $\Sigma$ in $\mathbb R^n$ with definite second fundamental form is such a section, namely of the cone parametrized by $(r\omega,r)$, $\omega\in\Sigma$, near $r=1$. If $\nu$ is a unit normal to $\Sigma$, then $(\nu,-\nu\cdot\omega)$ is normal to this cone. When we pair it with second derivatives along $\Sigma$, we get $r$ times the second fundamental form of $\Sigma$, while the radial direction lies in the kernel. So the estimate for sections gives the critical reverse square function estimate on $\Sigma$.

\subsection{Lower exponents by spatial projections}\label{sec:lower}

\begin{corollary}\label{cor:lower}
The estimates of Proposition~\ref{prop:transfer} and the corresponding
square function estimates for cones and sections hold with both norms
replaced by $L^r$, $2\le r\le p=2n/(n-1)$, with loss $h^{-\gamma}$
for every $\gamma>0$. At $r=2$ the constant is uniform in $h$.
\end{corollary}

The case $r=2$ follows from Plancherel's theorem, and the case $r=p$ is Proposition~\ref{prop:transfer}. In Appendix~\ref{app:plates} we interpolate between them.
The only additional ingredient is a maximal estimate of Di Plinio and Parissis \cite[Theorem C]{DPP} for averages over plates, with which we bound the projections to the caps, so that we can interpolate on full spaces of families $(f_\theta)$.

This proves Theorem~\ref{thm:main}: parts (a) and (b) are contained in Proposition~\ref{prop:transfer} and Corollary~\ref{cor:lower}, and part (c) follows from the paragraph on hypersurfaces in Section~\ref{sec:sections} together with Corollary~\ref{cor:lower}.

\section{Discussion}\label{sec:discussion}

Three questions remain: what happens when the curvature is not definite, how large the losses at the critical exponent really are, and what is true when the speed of the waves depends on the position. We begin with curvature that is not definite, where the square function estimate fails.

\begin{remark}[Definite curvature cannot be dropped]\label{rem:definite}
Suppose that the second fundamental form $\mathrm{II}$ of a hypersurface $\Sigma\subset\mathbb R^n$ is not definite at some interior
point. Then the estimate in Theorem~\ref{thm:main}(c) fails for every $r>2$. To see this,
we write $\Sigma$ near this point as a graph $\xi_n=\psi(\xi')$ with $\psi(0)=0$ and
$\nabla\psi(0)=0$. There is a unit vector $w$ with $\mathrm{II}(w,w)=0$, and hence
$\psi(tw)=O(|t|^3)$. So for $|t|\le ch^{1/3}$ the points $(tw,0)$ lie within $O(h)$ of $\Sigma$. We take
$N\sim h^{-1/6}$ caps with centers over $t_j=j\sqrt h$, $1\le j\le N$, and put
\[
 f_j(x)=e^{it_jw\cdot x'}\Phi(x),
\]
where $\Phi\ne0$ is a Schwartz function whose Fourier transform is a fixed bump rescaled to the box $|\xi'|\le ch^{2/3}$, $|\xi_n|\le ch$. Since
$|\nabla\psi|\lesssim h^{1/3}$ at the centers, the Fourier transform of $f_j$ is supported in the $j$th cap. The square
function is $N^{1/2}|\Phi|$. The sum is $\Phi$ times a Dirichlet kernel with $N$ terms in the variable $\sqrt h\,w\cdot x'$, whose period
$2\pi h^{-1/2}$ is much shorter than the scale $h^{-2/3}$ on which $\Phi$ varies. Therefore
\[
 \Big\|\sum_jf_j\Big\|_r\ge cN^{1-1/r}\|\Phi\|_r
 =cN^{1/2-1/r}\Big\|\Big(\sum_j|f_j|^2\Big)^{1/2}\Big\|_r ,
\]
and $N^{1/2-1/r}$ is a positive power of $1/h$.
\end{remark}

For the extension operator the situation is different. Stein's conjecture is expected to hold
whenever all principal curvatures are nonzero.

\begin{question}[Curvatures of both signs]
Let $\Sigma\subset\mathbb R^n$, $n\ge3$, be a compact hypersurface with nonzero Gaussian curvature whose principal curvatures do not all have the same sign. For which $q>\frac{2n}{n-1}$ is $E_\Sigma$ bounded on the scaling line $q=\frac{n+1}{n-1}a'$?
\end{question}

On this line the Stein--Tomas range $a\le2$ is known. For the hyperbolic paraboloid in $\mathbb R^3$, Stovall \cite{Stovall} went beyond this range,
and above the line there are results of Lee \cite{Lee}, Vargas \cite{Vargas} and Kim \cite[Theorem 1.3]{Kim}.

Our argument for the scaling line needs two inputs, the interior of the range and a gain for separated caps. If the curvatures have both signs, separation alone does not always give this gain: on the hyperbolic paraboloid, for example, two distant caps can be connected by a line in the surface, see \cite{Lee,Vargas}.

At the critical exponent itself some loss is unavoidable, at least on round cones. For these cones Temur \cite[Theorem 1 and Proposition 22]{Temur}
shows that the constant in the square function estimate is at least $c[\log(1/h)]^{1/p}$ and at most $C[\log(1/h)]^{5/p}$. For the round cone in $\mathbb R^3$, where $p=4$, Cushman, Demeter and Wu \cite{CDW} prove that the power $1/p$ is attained, and we expect the same in all dimensions and for all phases.

\begin{conjecture}[Sharp logarithm for square functions]\label{conj:log}
Let $n\ge2$ and $p=\frac{2n}{n-1}$. For every phase $\varphi$ as in Theorem~\ref{thm:main}, the estimate in part \textup{(b)} holds at $r=p$ with constant
$C[\log(2/h)]^{1/p}$.
\end{conjecture}

There is a parallel question for the extension operator. At the corner $a=q=\frac{2n}{n-1}$ it is unbounded, and by a theorem of Beckner,
Carbery, Semmes and Soria \cite{BCSS} even the restricted weak-type estimate fails for the sphere. The operator is still bounded on every ball of radius $R$. If $\Sigma$ is the boundary of a smooth convex body with positive curvature, Chen shows that its norm there is at least $c(\log R)^{(n-1)/(2n)}$ and, when the boundary is analytic, proves an upper bound with twice this power \cite[Theorem 1.8 and Remark 7.16]{Chen}. For the sphere this upper bound is in \cite[Corollary 9.1]{OAI}, and for the circle an estimate of H\"ormander \cite{Hormander} already gives the smaller power $1/4$, see the remarks after \cite[Corollary 9.1]{OAI}. We expect that the lower bound is sharp in all dimensions.

\begin{conjecture}[Sharp growth at the corner]\label{conj:corner}
Let $\Sigma\subset\mathbb R^n$, $n\ge3$, be a compact elliptic hypersurface and let $p_c=\frac{2n}{n-1}$. Then for all $R\ge2$ and all balls $B_R$ of radius $R$,
\[
 \|E_\Sigma g\|_{L^{p_c}(B_R)}\le C_\Sigma(\log R)^{1/p_c}\|g\|_{L^{p_c}(\Sigma)} .
\]
\end{conjecture}

For the sphere this would imply the Kakeya maximal estimate with the power $(n-1)/n$ of the logarithm, and this power cannot be improved \cite[Sections 9.2 and 9.3]{OAI}.

Our method does not give such bounds. It loses small powers of $h$ in the choice of the inner radius $b=h^{1-\epsilon}$, in the comparison with drift, and where we replace the phase by a polynomial.

Finally, our waves propagate in a homogeneous medium. Once the speed depends on the position, the geometry can focus wave packets into thin sets, and then even the local smoothing estimate fails in part of the Euclidean range \cite{MinicozziSogge}.

\begin{question}[Variable coefficients]
Let $M$ be a compact Riemannian manifold of dimension $n\ge3$. What is the largest $r$ for which the estimate
in Theorem~\ref{thm:main}(a) holds for the wave group $e^{-it\sqrt{-\Delta_M}}$, with angular
sectors of width $\sqrt h$ in local coordinates?
\end{question}

On surfaces, that is for $n=2$, the corresponding estimate with the square function of the wave itself holds at the critical exponent $r=4$ \cite{GLMX}, and with \cite{MSS} also the one with the initial data. The question about higher dimensions is raised in \cite{GLMX}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix

\section{Proof of Proposition~\ref{prop:current}}\label{app:current}

\emph{Tangency.} The differential of $\Phi=Z-\tau L(P/\tau)$ is
\[
 d\Phi=dZ-L(W)d\tau-\nabla L(W)\cdot(dP-Wd\tau).
\]
When we insert the components of \eqref{eq:Vv}, we see that it annihilates every $V_v$. Hence
$(\partial\Phi)A_0=0$, and $A_0=\chi\chi^*$ is positive semidefinite as an outer
product.

Let $g=g(\Phi/b)$. Since $\Phi$ is holomorphic, the chain
rule in \cite[(3.3)--(3.4)]{OAI} shows that the quaternionic gradient of $g$
lies in the image of $(\partial\Phi)^*$ and that its quaternionic Hessian
is a scalar multiple of $(\partial\Phi)^*\partial\Phi$. Thus
\[
 A_0^{\mathbb R}\nabla g=0,\qquad A_0^{\mathbb R}:D^2g=0 .
\]
If we differentiate the first identity, contract, and use the second one, we also get
$(\operatorname{div}A_0^{\mathbb R})\cdot\nabla g=0$. Both product
rules in the proposition follow from these three identities, including the one with two derivatives.

\smallskip\emph{A frozen frame.}
We compute the defects in a frame that is frozen at the evaluation point.
Let $s_0$ be the value of $s$ there, and freeze $\delta=(h/s_0)^{1/2}$,
$q_0=\nabla f(v_0)$, $L_0=L(q_0)$ and $J=H(v_0)^{1/2}$. We define a real matrix
$\Lambda$ by
\[
 \Lambda(t,x,z)=\big(t,\ q_0t+\delta Jx,\
              L_0t-\delta v_0\cdot Jx+\delta^2 z\big)
\]
and change variables by $s_0\Lambda$ in each of the three slots, including the
real spacetime slot. The new variables have tildes. Set
\[
 y=\delta^{-1}J(v-v_0),\qquad
 \widetilde f(y)=
 \delta^{-2}\big(f(v_0+\delta J^{-1}y)-f(v_0)
                       -\delta q_0\cdot J^{-1}y\big).
\]
The transformed physical phase is exactly
$k(-\widetilde T\widetilde f(y)+\widetilde X'\cdot y+\widetilde X_n)$,
since $s_0\delta^2=h$. For the auxiliary variables we find
\begin{align*}
 W&=q_0+\delta J\widetilde W,\qquad \widetilde W=\widetilde P/\widetilde\tau,
 & \widetilde s&=s/s_0,\\
 \widetilde L(w)&=\delta^{-2}\big(L(q_0+\delta Jw)-L_0+
                           \delta v_0\cdot Jw\big),
 & \Phi&=h\big(\widetilde Z-\widetilde\tau\widetilde L(\widetilde W)\big).
\end{align*}
A direct computation shows that $\widetilde L$ is related to
$\widetilde f$ as $L$ is to $f$, so it is the negative Legendre transform of $\widetilde f$ on the chart. Let $\widetilde V,\widetilde m$ be defined
by \eqref{eq:Vv}--\eqref{eq:mv} for this phase and the frequency $(k,y)$. Then
\[
 V_v=\Lambda\widetilde V_y,\qquad
 m_{\kappa,v}=(hs_0)^{-d/2}\widetilde m_{k,y},
\]
where the second formula uses $D^2\widetilde f=J^{-1}H(v)J^{-1}$.
The unit $e$ is unchanged. The real tensor therefore transforms by
\[
 A_0^{\mathbb R}=(hs_0)^{-d}\mathcal K\widetilde A_0^{\mathbb R}\mathcal K^t,
 \qquad \mathcal K=\Lambda\otimes I_3 ,
\]
and the coordinate derivative transforms
by $s_0^{-1}\mathcal K^{-t}$. Each contracted index cancels a matrix.
For the single divergence, the three remaining time rows of $\mathcal K$
are the original time rows of the identity. Consequently
\[
 s_0^j\mathcal D_j A_0=(hs_0)^{-d}\widetilde{\mathcal D}_j\widetilde A_0
 \quad (j=1,2)
\]
at the chosen point. The change
of variables is linear and constant throughout the differentiation.

\smallskip\emph{Localization.}
It remains to study the normalized expressions at $|\widetilde\tau|=1$.
We take smooth cutoffs to $|v-v_0|,|v'-v_0|,|\operatorname{Im}W|\le
2\delta\ell$ that equal one where these quantities are at most $\delta\ell$. We apply these cutoffs
to the symbols that result from the differentiation. Where one of them differs from one,
one of the two Gaussian factors is $O(\exp(-c\ell^2))$ by
uniform ellipticity and $k\asymp1$. All coefficients, Gaussian prefactors
and differentiated multipliers through order two cost at most a fixed
power of $h^{-1}$. There are $O(h^{-n})$ modes, so by Cauchy--Schwarz the discarded
part is $O_N(h^N)$ for every $N$. This remains true if we change each coefficient by a
factor of modulus one.

\smallskip\emph{Comparison with the quadratic phase.}
On the retained set we have $|y|,|y'|,|\widetilde W|\lesssim \ell$.
Taylor's formula at the origin gives, in each fixed norm of derivatives,
\[
 \widetilde f(y)=|y|^2/2+O_M(\delta(1+\ell)^{C_M}),\qquad
 \widetilde L(w)=-w\cdot w/2+O_M(\delta(1+\ell)^{C_M}).
\]
The second estimate uses the uniform holomorphic chart.

We have to make sure that
these estimates still apply after the Gaussian factors are removed. For this we
expand each differentiated pair by the product rule and leave its two
undifferentiated scalar modes $\widetilde B=\widetilde m\widetilde U$ at the evaluation
point as independent complex numbers. For a physical derivative
in slot $\mu$, put $\pi=k(-\widetilde f(y),y,1)$. Then
\[
 \partial_\mu\widetilde B=i\pi_\mu\widetilde B,\qquad
 \partial_\mu\overline{\widetilde B}=-i\pi_\mu\overline{\widetilde B}.
\]
In particular, the factor inside the embedding in the column
has the negative sign. On the adjoint row we take the quaternionic
adjoint of the differentiated column, which reverses the order of
the factors. Auxiliary derivatives of the amplitudes
contribute derivatives of $\log\widetilde m$ and their products.
The remaining derivatives fall on $\widetilde V$ and on
$\widetilde\tau/|\widetilde\tau|$. The resulting real bilinear coefficients
are therefore smooth expressions of polynomial growth, and all their frequency derivatives have the same
property. The only quantities that are inverted in them
are radial variables, $|\widetilde\tau|$, $\widetilde\tau$ and the
uniformly positive Hessian of $\widetilde f$. If we replace both normalized
functions by their quadratic parts, each coefficient changes in $C^M$
by $O_M(\delta(1+\ell)^{C_M})$.

The sum \eqref{eq:pair-defect} does not change when we symmetrize its coefficient in the two input slots, and we do this first.
For the quadratic parts the symmetrized real bilinear coefficient vanishes
identically, because the current of \cite[Proposition 2.2]{OAI} has
zero column divergences for every finite sum with arbitrary complex
amplitudes. We polarize this identity and its divergence at the evaluation
point, where the two scalar values are arbitrary because both Gaussian
weights are positive. Finally the factor $(hs_0)^{-d}$
is absorbed into the two original $B$ factors, and $J,J^{-1}$ are
uniformly bounded. Smooth radial cutoffs that equal one on the frequency
support complete the claimed extension of the symbols.\qed

\section{Proof of Proposition~\ref{prop:averaging}}\label{app:averaging}

For the first bound we need the norm on $L^p$ of the multiplier $e^{ia\cdot v}$.
We localize it by a fixed smooth cutoff in $\eta=h\xi$
that equals one on the input patch and is supported where $\eta_n>0$.
After a rotation of the first $d$ coordinates the phase becomes
$|a|\eta_1/\eta_n$, so only two coordinates incur a derivative
cost. Let $K_a$ be the Euclidean inverse Fourier kernel in the
scaled variables, and set
\[
 Y=\big(X_1/\langle a\rangle,X_2,\ldots,X_{n-1},X_n/\langle a\rangle\big).
\]
Plancherel applied to derivatives of the symbol gives
$\|\langle Y\rangle^{n+1}K_a(X)\|_2\lesssim 1$. Since
$\|\langle Y\rangle^{-n-1}\|_2\lesssim\langle a\rangle$, it follows from Cauchy--Schwarz that $\|K_a\|_1\lesssim\langle a\rangle$, and neither rescaling nor periodizing increases this $L^1$ bound. We then interpolate the resulting $L^\infty$ bound with the uniform $L^2$ bound and obtain
\[
 \|f_a\|_p\lesssim\langle a\rangle^{1-2/p}\|f\|_p=\langle a\rangle^{1/n}\|f\|_p .
\]
In polar coordinates, the part of the integral of $\|f_a\|_p^2$ with $|a|\ge1$ is
at most a constant times $\|f\|_p^2$ times
\[
 \int_1^\infty t^{2/n-\beta-1}\langle h^2t\rangle^{-4}\,dt .
\]
This integral is bounded for $n\ge3$ and $O_\rho(h^{-2\rho})$ for $n=2$.
Together with Minkowski's inequality this proves \eqref{eq:angular-input}.
The lower bound for $\mathcal M_h[f]$ comes from the atom of $\nu_h$.

For the second assertion we define
$K_\delta(y)=\delta^d\langle\delta y\rangle^{-N}$ and claim that
\begin{equation}\label{eq:angular-Schur}
   (K_\delta*\nu_h)(x)\lesssim_\rho \delta^{-\beta}w_h(x).
\end{equation}
Since $\langle x\rangle\le\delta^{-1}\langle\delta x\rangle$,
$h^2\le\delta$ and $N>d+\beta+4$, we have
$K_\delta(x)\lesssim\delta^{-\beta}w_h(x)$, which treats the atom.
For the rest of $\nu_h$ we split the convolution integral. Where $|a|\le |x|/2$ we use
$K_\delta(x-a)\lesssim K_\delta(x)$ and the bounded mass of $\nu_h$. Where
$|a|>|x|/2$ we use $w_h(a)\lesssim w_h(x)$ and $\|K_\delta\|_1\lesssim 1$. This proves the
claim.

Next we write the double sum as an integral
of separated products, by Fourier inversion of $D$. Let $(t,y)$ be the dual
variables to $(k,v)$, and $(\widetilde t,\widetilde y)$ those to
$(\widetilde k,\widetilde v)$. The coefficient of the integral is bounded by
\[
 C A R^{2d}
 K_\delta(y)\langle t\rangle^{-N}
 K_\delta(\widetilde y)\langle\widetilde t\rangle^{-N}.
\]
To see this, we apply $(1-\Delta_{k,u})^N$ and its counterpart in the
other pair before integration, and use the volume of the support in the
rescaled variables and the two Jacobians $\delta^d$.
The first modulated factor has modulus
$|U_{a+y}(X+ht e_n)|$, with both shifts reversed for a conjugated
factor. The majorants are even, so the same bounds apply to
either sign. Up to the factor $C A R^{2d}$, the absolute value of the double sum is therefore bounded
by the product of two expressions of the form
\[
 \iint K_\delta(y)\langle t\rangle^{-N}
                   |U_{a+y}(X+ht e_n)|\,dy\,dt .
\]
By Cauchy--Schwarz, the square of this expression is at most a constant times the same
integral with the modulus squared. We integrate in $a$ against $\nu_h$ and control the angular shifts
by \eqref{eq:angular-Schur}. The radial
shifts cost only
\[
 J_h(X+ht e_n)\lesssim \langle t\rangle^M J_h(X),
\]
term by term on the lattice, and $N>M+1$. Hence the square,
averaged with $d\nu_h$ and $J_h$, is bounded by
$C\delta^{-\beta}\mathcal M_h[U]$. Now \eqref{eq:angular-error} follows when we apply
Cauchy--Schwarz to the two factors in these same measures.\qed

\section{Proof of Lemma~\ref{lem:drift}}\label{app:drift}

Both bounds follow when we insert a suitable function $\eta$ into \eqref{eq:weak-drift}.
Our test functions are nonnegative, Lipschitz and compactly supported. Apart from the corner of a positive part
they have bounded second derivatives. They are admissible, because
we can mollify them by nonnegative kernels and integrate against the smooth function $F$ on
their compact supports. The corner of a positive part contributes a nonnegative
measure to the Laplacian, which only helps.

\emph{Proof of \eqref{eq:driftout}.} We take $\eta$ to be the product of
\[
 g(s)=\big(s^\alpha-(3b/2)^\alpha\big)_+,
\]
a smooth nonnegative cutoff in $s$ that equals
one up to $s_*$ and zero from $2s_*$ onward, and
$w(T)=\cos^2(\pi T/4)$ on $[-2,2]$, extended by zero.
With $c=\pi^2/8$ we have $w''=c(1-2w)$ inside the interval, and
$|w'|\le C_0\sqrt w$. For $3b/2<s<s_*$ the Laplacian is
\[
 \Delta\eta=\alpha^2 s^{\alpha-2}w+cg(1-2w).
\]
We choose $s_*$ so small that $2cg w\le(\alpha^2/4)s^{\alpha-2}w$. On
the right side of \eqref{eq:weak-drift}, the radial part of $s^{-1}|\nabla\eta|$ together with
$s^{-2}\eta$ is at most $(1+\alpha)s^{\alpha-2}w$. The time derivative
divided by $s$ is at most $C_0(g+s^{\alpha-2}w)$ by Young's
inequality, since $g\le s^\alpha$. For small $\zeta$ we conclude that
\[
 \Delta\eta-\zeta\big(s^{-1}|\nabla\eta|+s^{-2}\eta\big)
 \ge c_\alpha s^{\alpha-2}w
 \qquad(3b/2<s<s_*).
\]
All negative contributions come from $\mathcal A$ and
are bounded there by a constant. Hence
\[
 \int_{3b/2<s<s_*}F s^{\alpha-2}w\lesssim_\alpha\int_{\mathcal A}F,
\]
and \eqref{eq:driftout} follows, because $s^{\alpha-2}w\gtrsim b^{\alpha-2}$ when $2b<s<3b$ and
$|T|\le1$.

\emph{Proof of \eqref{eq:driftin}.} Let $l=1+8\alpha$ and $B=3b/2$. For $R<3$ we use
\[
 \eta=\big[s^\alpha R^{-l}(t^2-m)\big]_+,\qquad
 t=1-(R/3)^l,\quad m=(B/s)^\alpha ,
\]
extended by zero. Its support stays away from $s=b$
and $R=3$ for each $b>0$. On the set where $\eta>0$ we write $r=s/R$. In units of
$s^{\alpha-2}R^{-l}$ the Laplacian of $\eta$ there is
\[
 \alpha^2t^2+l\alpha r^2(6-8m)+l(l+1+2\alpha)r^2(1-t)^2.
\]
This follows when we expand
$R^{-l}t^2=R^{-l}-2\cdot3^{-l}+3^{-2l}R^l$, note that $s^\alpha m$ is constant, and use
$\Delta R^a=a(a+1)R^{a-2}$ in three dimensions.
In the same units $s^{-2}\eta+s^{-1}|\nabla\eta|$ is bounded by
$(1+\alpha)t^2+3lr t$.

We compare the two expressions. If $m\le1/2$, then $6-8m\ge2$ and the Laplacian dominates
$c_\alpha(t^2+r^2)$ in these units. If $m>1/2$, then
$t^2>m>1/2$ and $s<2^{1/\alpha}B$. In that case $r$ is small for $R>Cb$ when $C$ is
sufficiently large, and the same lower bound holds. For small $\zeta$ the
difference
$\Delta\eta-\zeta(s^{-1}|\nabla\eta|+s^{-2}\eta)$ is therefore nonnegative for $R>Cb$.
For small $b$ all of $\mathcal A$ lies in the set where $\eta>0$, and there the difference is
bounded below by a positive constant. Inside $R\le Cb$
its negative part has size at most $C_\alpha b^{\alpha-2-l}$
on a set of volume $O_\alpha(b^3)$. Altogether
\[
 \int_{\mathcal A}F\lesssim_\alpha b^{1+\alpha-l}\sup_{\{s>b,\,R\le Cb\}}F ,
\]
and $1+\alpha-l=-7\alpha$. Since $b^{-7\alpha}\le b^{-8\alpha}$, this proves
\eqref{eq:driftin}.\qed

\section{Error terms and boundary flux}\label{app:energy}

In this appendix we prove \eqref{eq:relerr} and \eqref{eq:flux} and verify the signs in \eqref{eq:adjoint-identity}. The notation is that of Section~\ref{sec:energy}.

\smallskip\emph{Proof of \eqref{eq:relerr}.} The regularizer $h^{50n}\mathcal C(\mathcal H r)$ has zero divergence, and by exact tangency the cutoff $\varpi$ factors out of the differentiated expression. We apply \eqref{eq:angular-error} to the modes in \eqref{eq:pair-defect}, with $R=\log(1/h)$ and with their spatial exponentials taken out of the coefficients; the squared density on the right is the averaged time entry before the cutoff, so we can multiply back by $\varpi$ and sum over $\theta$ in the diagonal case. The discarded errors remain smaller
than every power of $h$. Indeed there are $O(h^{-d/2})$
pieces by separation, and the sum of their $L^2$ norms is $O(h^{-d/4})$.
Any change of normalization or merging of repeated frequencies therefore
costs at most a fixed power, which the shared regularizer absorbs.

On the wall $r=0$, wherever $\varpi$ is nonzero, we have $|W|\ge\sqrt3 w_0/2$.
The centers $\nabla f(v)$ tend uniformly to zero. Hence on $r=0$
\[
 \|A_w\|=O_N(h^N)\qquad\text{for all }N,
\]
since $s/h\ge h^{-\epsilon}$.
For later use we also note that $\mu\le C h^{-5n}$ everywhere. The sum of the absolute
Fourier coefficients is $O(h^{-n/2-d/4})$ by the lattice count and
Cauchy--Schwarz, $m_{\kappa,v}\lesssim h^{-d}$, and the added time
entry is controlled by \eqref{eq:fiber-bounds} and the factor $h^{50n}$.
In particular $\mu^{1/d}\le\lambda$ for sufficiently small $h$.

\smallskip\emph{Signs in \eqref{eq:adjoint-identity}.} We integrate
$\int\eta A^{\mathbb R}:D^2 u$ by parts twice on the full moving domain.
The boundary term is $\int\eta\,\mathcal W$, since $u=0$ on the wall and the
cofactor annihilates $\mathcal G r$. The interior integral is
\[
 \int u(\mu\Delta\eta+2\mathfrak d_z\cdot\nabla\eta+\eta\operatorname{div}\mathfrak d).
\]
Since $A:B=0$, the Schur complement gives
\[
 A:\mathcal H u=A:\Xi+\lambda^{-1}\det\mathcal H(B_0+u).
\]
The last determinant is canceled by the Laplacian of the second
term defining $F$, exactly as in \cite[Proposition 4.2]{OAI}. To see this, one
differentiates the determinant along $B_0+t u$ and integrates by parts
with its divergence-free cofactor. On $(\mathcal G r)^\perp$
the form agrees with $B+t(u/r)\mathcal H r$. Its restriction has
the common null line of $J$, so this boundary contribution is zero.

\smallskip\emph{Proof of \eqref{eq:flux}.} We compare $u$ with two barriers. For small $h$, the function $h^{-10n}r$ has spatial determinant, after
adding $B_Y$, larger than $\lambda\mu$, by
\eqref{eq:fiber-bounds} and the rank-one background. Hence
\[
 0\le u/r\le h^{-10n}.
\]
For a lower bound on $|u|$ we consider a fixed small ball in $(W,Q)$
about zero. There the spatial ball of radius $c h$ about any point $Y_0$ lies
inside the fiber. On this ball the barrier
$c' h^{50n/d}(|Y-Y_0|^2-c^2h^2)$ has determinant, after
adding $B_Y$, at most $\lambda\mu$ for a small fixed $c'$, since
$\mathcal H_Y |Y-Y_0|^2=6I$. By comparison
\[
 -u(Y_0)\gtrsim h^{2+50n/d}.
\]
Together with \eqref{eq:Fsize} and the
volume of the fiber this gives a uniform polynomial lower bound for $F$. On the other hand
$\mathcal G r=O(b^{-1})$ on the wall, so $\mathcal W=O_N(h^N)F$ for all
$N$.

\section{Proof of Lemma~\ref{lem:comparison}, continued}\label{app:comparison}

We prove \eqref{eq:initial} and \eqref{eq:final}. The notation is that of Section~\ref{sec:compare}.

\emph{Proof of \eqref{eq:initial}.} Set $\sigma=s/h$ and write $G_{\theta,a}$
for the angular modulation of $G_\theta$. Define $P_*$ by
\[
 P_*^d=J_{C_*s}*_X\int\sum_\theta |G_{\theta,a}(T)|^2\,d\nu_h(a)
\]
for a fixed large $C_*$. On the fixed torus we have $P_*^d\gtrsim h^{n+4}$, which follows from
the atom, the normalization, and the nearest period of the kernel.
We also have $|\nabla_X^j P_*|\lesssim (C_*s)^{-j}P_*$ for $j=1,2$, as we see by
differentiating the kernel and then taking the root.
We claim that
\[
 \mu_d\lesssim s^{-2d}\sigma^{m_n}P_*^d,\qquad
 0\le u/r\lesssim \sigma^{m'_n}P_* ,
\]
where $u$ is the diagonal potential.

For the first part of the claim we
multiply the Gaussian by a fixed smooth cutoff to the scaled frequency
patch. By the chain rule, its derivatives in $\xi h$ through order $M=2n+4$ are at most
$C(hs)^{-d/2}\sigma^M$. We integrate by parts and
periodize, and find that the absolute kernel is
bounded by this constant times $J_h$. After squaring by Jensen's inequality we use
\[
 J_h*J_h\lesssim J_h\lesssim(C_*s/h)^n J_{C_*s}.
\]
The convolution bound follows by splitting the Euclidean convolution
according to which argument has length at least half the output length,
and then periodizing. The regularizer is absorbed by the lower bound
on $P_*^d$.

For the second part we show that
\[
 \mathcal H_Y(rP_*)\ge \tfrac12P_*\mathcal H_Y r\qquad\text{for large }C_*.
\]
The term with two derivatives on $P_*$ costs $O((C_*s)^{-2}P_*)$ in operator norm.
The mixed terms are bounded as forms in absolute value by
$\tfrac14 P_*\mathcal H_Yr+C(C_*s)^{-2}P_* I$, by
\eqref{eq:fiber-bounds}. If we add $B_Y$ to the Hessian of
$C'\sigma^{m'_n}rP_*$, we obtain a determinant of at least
$c\lambda(C'\sigma^{m'_n} s^{-2}P_*)^d$. We choose $m'_n$ and $C'$
large and compare with the Dirichlet solution as in
\cite[Section 5]{OAI}. This proves the claim.

The fiber volume and \eqref{eq:Fsize} now give
\[
 F_d\lesssim b^2\sigma^{m''_n}\int P_*^{d+1}\,dX .
\]
We still have to bound this integral by the initial data. The squared angular estimate \eqref{eq:angular-input} also holds
with a sum of squares over $\theta$ on both sides. To see this, we apply the
scalar $L^p$ multiplier bound for each $a$ to sums with random signs,
use Khintchine's inequality, and then integrate using Minkowski's inequality.
The time multiplier restricted to the fixed chart has an integrable
kernel of norm at most $C(1+|T|/h)^M$ by the same derivative estimate, and
it acts on the vector $(g_\theta)$ with this bound. Since $p=2(d+1)/d$ and
$\sigma,1+|T|/h\lesssim_C h^{-\epsilon}$, we obtain
\eqref{eq:initial}.

\emph{Proof of \eqref{eq:final}.} We use centers with $|W|\le h^\epsilon$ and
$|Q|\le 1/400$. A spatial ball of radius $c h$ in the fiber about such a center stays
within $|W|\le 2h^\epsilon$, $|Q|\le1/100$, since $h/b=h^\epsilon$.
On this enlarged center set the Gaussian exponent is bounded on the
data, and also on a slope cutoff of width $C' h^\epsilon$ that contains the
data. The inverse symbol with that cutoff has derivatives through order $M$
bounded by $C(hs)^{d/2}h^{-O_n(\epsilon)}$. We may therefore invert the time row
for the atom $a=0$. By the same kernel estimate and Jensen's inequality,
throughout the ball centered at $(X,P,Z)$ we have
\[
 \mu_c\ge m_X=c_1(hs)^{-d}h^{m_n\epsilon}|G(T,X)|^2
\]
for a sufficiently large dimensional $m_n$. Here the inversion
is at the center's real coordinate for each choice of imaginary
coordinates in the ball, and translations by $O(h)$ change $J_h$
by at most a constant factor. We compare with the quadratic barrier
$c_2m_X^{1/d}(|Y-Y_0|^2-c^2h^2)$ as in Appendix~\ref{app:energy} and find
\[
 -u(Y_0)\gtrsim h^2m_X^{1/d},
\]
since $m_X^{1/d}\le\lambda$.
It remains to integrate $(-u)\mu_c$ over the centers and to apply \eqref{eq:Fsize}.
The imaginary volume of the centers is comparable to $b^2s^{2d}h^{2d\epsilon}$. We have $1+1/d=p/2$ and
$dp/2=n$. Apart from the factor $b^2$ and powers $h^{O_n(\epsilon)}$, the powers of $h$ and $s$ therefore combine to
\[
 h^2s^{2d}(hs)^{-d p/2}=\sigma^{n-2}\ge1 .
\]
This proves \eqref{eq:final}.\qed

\section{Proof of Proposition~\ref{prop:transfer}}\label{app:transfer}

\subsection{Removing the spatial period}
We retain the cap supports by a common band-limited spatial cutoff.
Choose a fixed smooth compactly supported function $\psi$ in the
scaled annulus that equals one on a neighborhood of the scaled spatial
patch. The kernel $K_h$ of $U(t)\psi(hD)$ satisfies, for $|t|\le1$,
\begin{equation}\label{eq:kernel-away}
 |K_h(t,X)|\lesssim h^{-n},\qquad
 |K_h(t,X)|\lesssim_A h^A\langle X\rangle^{-A}
                \quad (|X|\ge R_0).
\end{equation}
For the second bound we take $R_0>2+2\sup_{\operatorname{supp}\psi}|\nabla\varphi|$
and integrate by parts in the scaled frequency, where the gradient
of $X\cdot\eta-t\varphi(\eta)$ has size at least $|X|/2$.

We tile space by unit cubes $Q$ centered at $z\in\mathbb Z^n$.
For the estimate on $Q$ we translate its center to zero and write
$F_\theta(X)=f_\theta(z+X)$ and $F=\sum_\theta F_\theta$.
For fixed $B>2n$ set
\[
 N_z=\|\langle X\rangle^{-B}S((F_\theta)_\theta)(X)\|_p .
\]
Then $\sum_z N_z^p\lesssim\|S(f)\|_p^p$, and
$\|\langle X\rangle^{-B}F\|_p\lesssim h^{-d/4}N_z$ by packing.
Let $\chi$ be a smooth function that equals one within distance $2R_0$ of the
centered cube and is supported in a fixed larger ball. We use a fixed
torus with side length $L$ so large that this ball lies in the
central half of its fundamental cube and all nonzero $L\mathbb Z^n$
translates of the centered unit cube have distance at least $2R_0$
from the ball.

We cut $\widehat\chi$ off smoothly at radius $h^{-1/3}$ by a dilated
bump that equals one near zero, and obtain $\chi_h$ in physical space.
The difference $\chi_h-\chi$ is $O_A(h^A)$ in every fixed Schwartz
seminorm for every $A$, by rapid decay. Now we periodize
$\chi_h F_\theta$ on this torus. Its frequencies are lattice samples
of the Euclidean transform. They lie in fixed enlargements of $P_\theta$,
since multiplication by $\chi_h$ widens the directions by $O(h^{2/3})$.
The periodic input square function has $L^p$ norm at most $C N_z$. To see this,
we apply the triangle inequality in $\ell^2$ and $L^p$ over
the translates of the fundamental cube and use the uniform rapid decay
of $\chi_h(X)\langle X\rangle^B$.

By Fourier series, the periodic output is the periodization of
$K_h*(\chi_h F)$ in space, since $\psi(hD)$
equals one on the enlarged supports for small $h$.
We claim that on the centered cube it differs from $U(t)F$ by $O_A(h^A)N_z$,
uniformly for $|t|\le1$. If we replace $\chi_h$ by $\chi$
in the periodization, the error is of this size by the bound
\[
 \sup_X\sum_{m\in\mathbb Z^n}|K_h(t,X+Lm)|\lesssim h^{-n}
\]
and H\"older's inequality with weights. The omitted part $(1-\chi)F$ in the central
copy and all other copies of $\chi F$ are controlled by the
second estimate in \eqref{eq:kernel-away}. There we take the power
larger than $A+B+2n+d$ to absorb the weight, the cap count and
the lattice sum. This proves the claim. We apply Theorem~\ref{thm:periodic} with arbitrarily
small loss and sum the $p$-th powers over $Q$. This gives
\eqref{eq:free-transfer}.

\subsection{Reproduction from a bounded interval}
Let $P_j^{\rm Leg}$ be the Legendre polynomials, normalized to equal one at the point $1$, and put
\[
 H_m(u)=\sum_{j=0}^m \frac{2j+1}{2}
         P_j^{\rm Leg}(0)P_j^{\rm Leg}(u),\qquad -1\le u\le1 .
\]
By orthogonality, integration against $H_m$ reproduces the value at zero of every polynomial
of degree at most $m$. Since $|P_j^{\rm Leg}|\le1$
on this interval, we have $\|H_m\|_\infty\le(m+1)^2$.
For $m=\lceil\log(1/h)\rceil$ define
\[
 r_m(v)=1-\int_{-1}^1 H_m(u)e^{-iuv}\,du.
\]
On $|v|\le 2C_0+1$, for each fixed $J$ and $m\ge J$,
\[
 \max_{0\le j\le J}|r_m^{(j)}(v)|
 \ \lesssim_{J,C_0}\ (m+1)^2
       \frac{(2C_0+2)^{m+1}}{(m-J+1)!}
 \ \lesssim_{J,C_0,A} h^A
\]
for every $A$. To prove this for the $j$th derivative, we multiply the Taylor polynomial of
degree $m-j$ of the exponential in $u$ by $(-iu)^j$. The resulting
polynomial is reproduced exactly, and only the indicated remainder is left.

Write $g=\sum_\theta g_\theta$. With the convention
$e^{it\lambda}$ for synthesis in time we have
\begin{equation}\label{eq:bounded-reproduction}
 g(t)=\int_{-1}^1 H_m(u) U(u)g(t-u)\,du+\mathcal R_h g(t),
\end{equation}
where the multiplier of $\mathcal R_h$ is
$\psi(h\xi)\chi_0(v)r_m(v)$ with $v=\lambda+\varphi(\xi)$. Here
$\chi_0$ is a smooth cutoff that equals one on $[-C_0,C_0]$ and is supported in $|v|<2C_0+1$.
This multiplier is supported on a set of volume $O(h^{-n})$.
Its derivatives through order $2n+4$ are $O_A(h^A)$ for every
$A$ by homogeneity, since all derivatives of positive order of
$\varphi$ are bounded there. If we increase the power in the derivative bound and
integrate by parts, we obtain a kernel whose
$L^1$ norm is $O_A(h^A)$. For sufficiently small $h$ the last term of
\eqref{eq:bounded-reproduction} can therefore be absorbed in the left side
in $L^p$.

For each unit interval $I_j=[j,j+1]$ we substitute $r=t-u$ in
\eqref{eq:bounded-reproduction}. By Minkowski's inequality and
\eqref{eq:free-transfer}, the norm of the integral on this slab
is at most
\[
 C_\gamma(m+1)^2 h^{-\gamma/2}
   \int_{j-1}^{j+2}\|S(g)(\cdot,r)\|_{L^p_X}\,dr .
\]
Here for each $r$ the output times obey $|t-r|\le1$, and the data
are the actual spatial slices $(g_\theta(\cdot,r))_\theta$.
By H\"older's inequality and bounded overlap we can sum the $p$-th powers over $j$. The remaining loss absorbs the
logarithms, and this proves \eqref{eq:sector-transfer}.
When $h$ is bounded away from zero, both assertions follow from the
bounded cap count and smooth compact frequency localization.\qed

\section{Lower exponents}\label{app:plates}

\begin{proof}[Proof of Corollary~\ref{cor:lower}]
We interpolate on spatial initial data, before we apply \eqref{eq:bounded-reproduction}.
In this way the only maximal estimate that we need is a spatial one for
plates of codimension one, and not one for space-time wave packets. For a unit
vector $\omega$ and $0<\delta\le1$ let $A_{\omega,\delta}$ be the uniform probability density on
the plate $\{|x|\le 1,\ |x\cdot\omega|\le\delta\}$. By a theorem of Di Plinio and Parissis \cite[Theorem C]{DPP}, the maximal operator over all such plates has norm $O(\log(2/\delta))$ on $L^2$. On $L^\infty$ its norm is at most one, and interpolation gives
\begin{equation}\label{eq:plates}
 \big\|\max_\omega|A_{\omega,\delta}*F|\big\|_{L^n(\mathbb R^n)}
 \le C_n\log(2/\delta)\,\|F\|_{L^n(\mathbb R^n)}
\end{equation}
for every finite set of directions $\omega$.

\emph{Projections to caps.}
We take smooth multipliers $\Pi_\theta$ that equal one on $P_\theta$
and are supported on fixed enlargements. Smooth cutoffs of
$h\xi\cdot\omega_\theta$ to a compact interval away from zero and
of $\sqrt h\,\operatorname{proj}_{\omega_\theta^\perp}\xi$ to a fixed
ball suffice. Their kernels have absolute values bounded by
\[
 W_\theta(X)=C_M h^{-(n+1)/2}
 \big(1+|X|/\sqrt h+|X\cdot\omega_\theta|/h\big)^{-M}
\]
for arbitrarily large fixed $M$. By dyadic dilation these functions are
majorized by a summable series of probability plate kernels with
aspect ratio $\delta=\sqrt h$ and radii $2^j\sqrt h$, $j\ge0$,
with weights $C_M2^{-j(M-n)}$. By \eqref{eq:plates}, the maximal
function of the $W_\theta$ is bounded on $L^n$ with norm $O(\log(2/h))$. Since $(p/2)'=n$, Cauchy--Schwarz and
duality give
\[
 \Big\|\sum_\theta|\Pi_\theta f_\theta|^2\Big\|_{p/2}
 \lesssim\Big\|\sum_\theta W_\theta*|f_\theta|^2\Big\|_{p/2}
 \lesssim \log(2/h)\|S(f)\|_p^2 .
\]

\emph{Interpolation.}
By \eqref{eq:free-transfer}, the map $(f_\theta)\mapsto\sum_\theta U(t)\Pi_\theta f_\theta$ is therefore bounded from the
full space $L^p(\ell^2)$ of inputs to $L^p$ on the unit time range,
with arbitrarily small power loss.
At exponent two the corresponding uniform bound follows from
Plancherel and bounded overlap. We interpolate on these full spaces
and then restrict to the original supports. The proof in Appendix~\ref{app:transfer} from
\eqref{eq:bounded-reproduction} onward applies verbatim at each
intermediate exponent, and the power loss absorbs the logarithmic
factors. At exponent two we use Plancherel directly also
for the sectors and sections.
\end{proof}

\section{Necessity of the condition on the Lorentz indices}\label{app:lorentz}

We prove that $u\le w$ is necessary in Theorem~\ref{thm:knapp} when the patch has nonempty relative interior.
We superpose caps of many different sizes. Take $J$ disjoint small caps in one interior chart, with centers $\omega_j$ and radii $r_j$ that decrease
geometrically by a sufficiently large factor. In the case of the cone we also restrict to $1<r<2$. We give each cap a smooth
nonnegative bump of height $r_j^{-d/a}$ with a plateau of measure comparable
to that of the cap. The sum of the bumps has $L^{a,u}$ norm $O(J^{1/u})$,
also after separate modulations, as we see by rearranging the geometric levels.

By Taylor expansion, the output of the $j$th bump has modulus at least $c r_j^{d/a'}$ on a box of volume
comparable to $r_j^{-d-2}$, with tangential widths
$c r_j^{-1}$ and normal width $c r_j^{-2}$ in physical space.
In the case of the cone we also impose $|t+x\cdot\omega_j|<c$, which changes the volume only by a constant. Each unmodulated
output vanishes at infinity. On the patch this is stationary phase. On
the cone it follows from the same estimate when $|x|$ is large, and from integration by parts in the radial variable
when $|t|\gg1+|x|$.

We can translate the output of a bump by a modulation of the bump. On the patch we multiply by $\exp(-ix_j\cdot\omega)$, and on the cone by
$\exp(-ir(x_j\cdot\omega+t_j))$, which translates by $(x_j,t_j)$. In this way we move the finitely many
boxes so far apart that the sum of all other
outputs on each box is at most half its lower bound. The distribution
function on disjoint geometric height intervals now gives the lower bound
$cJ^{1/w}$ for the $L^{q,w}$ norm of the output, where we use $d/a'=(d+2)/q$.
Letting $J\to\infty$ we find $u\le w$.\qed

\end{document}